\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[width=155.5mm,height=237mm,headheight=15pt,headsep=7mm,footskip=12mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{links}{HTML}{163B56}
\usepackage[unicode,colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Modularity of elliptic curves over number fields and sharp multiplicity bounds for Frobenius traces},pdfauthor={justin},pdfsubject={The modularity conjecture for elliptic curves, strong multiplicity one, and the generalized Eichler--Shimura conjecture, isogeny classes}}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}\newcommand{\A}{\mathbb A_K}\newcommand{\Af}{\mathbb A_{K,f}}
\newcommand{\OO}{\mathcal O}\newcommand{\OK}{\OO_K}
\newcommand{\N}{\mathfrak N}\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\SO}{\mathrm{SO}}\newcommand{\U}{\mathrm U}
\newcommand{\WD}{\mathrm{WD}}\newcommand{\Fss}{\mathrm{F\text{-}ss}}
\newcommand{\rec}{\operatorname{rec}}\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\eps}{\varepsilon}\newcommand{\lieg}{\mathfrak g}
\newcommand{\HH}{\mathcal H}\newcommand{\Unit}{\mathcal D}
\newcommand{\sgn}{\operatorname{sgn}}\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\AI}{\operatorname{AI}}\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Sw}{\operatorname{Sw}}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lbar}{\overline{\Q}_{\ell}}
\newcommand{\Mhyp}{\textup{(M)}}\newcommand{\Ghyp}{\textup{(G)}}\newcommand{\Whyp}{\textup{(W)}}
\newcommand{\gln}{\texttt{constantterm/gln}}
\newcommand{\code}[2]{\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Challenge.lean\#L#1}{#2}}
\newcommand{\res}[2]{\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L#1}{#2}}

\newcommand{\de}{\overline d}

\newcommand{\trset}{\mathcal T}

\newcommand{\Sref}[1]{\S\ref{#1}}
\newcommand{\Aut}{\operatorname{Aut}}

\begin{document}
\title[Modularity of elliptic curves and Frobenius traces]{Modularity of elliptic curves over number fields and sharp multiplicity bounds for Frobenius traces}
\author[justin]{justin}
\date{3 January 2027}
\begin{abstract}
We study the modularity conjecture for elliptic curves over number fields and the determination of Hecke eigenspaces by incomplete prime data. Under explicit classical hypotheses from the anonymous constantterm/gln development, we deduce both formulations of Jack Thorne (Conjectures 2.5 and 2.6) for curves $E/K$ with $\operatorname{End}_K(E)=\mathbf Z$. We compute the ordinary and generalized eigenspaces in every degree, level and real sign. For the generalized Eichler--Shimura conjecture we obtain the elliptic curve or fake elliptic curve alternative of Guitart, Masdeu and \c{S}eng\"un and extend it to arbitrary Hecke fields for trivial central character.

Let $M$ be the field of definition of the geometric endomorphisms of $E$. If the tested primes have relative upper density $\delta>0$ among primes splitting completely in $M$, at most $\lfloor 1/\delta\rfloor$ weight-two cuspidal representations have the prescribed traces. This bound assumes only weak Galois attachment and is unconditional over totally real and CM fields. It is attained for every $0<\delta\le1$, giving sharp total-density thresholds of $1/2$ without complex multiplication and $3/4$ with geometric complex multiplication. We classify simultaneous agreement by a finite abelian extension of $M$, distinguish finite from density-zero exceptions, and give an unconditional Rankin--Selberg criterion for comparison on abelian Frobenius classes over any number field.

For elliptic curves themselves we obtain an unconditional sharp bound over every number field, allowing all endomorphism types. At fixed $E$ and $\delta$, the maximum number of isogeny classes is the largest power of two at most $1/\delta$, except for geometric endomorphism algebra $\mathbf Q(\sqrt{-3})$, when the maximum is the largest $2^i3^j$ in that range.
\end{abstract}
\maketitle

\section{Introduction}\label{s:intro}

Let $E$ be an elliptic curve over a number field $K$ with $\End_K(E)=\Z$. At a prime $v$ of good reduction write $q_v=\#k_v$ and
\[
 a_v(E)=q_v+1-\#\widetilde E(k_v).
\]
The modularity conjecture for elliptic curves over number fields relates these integers to the action of Hecke operators on the cohomology of locally symmetric spaces for $\GL_2/K$. Its local Langlands formulation prescribes a representation at every finite place, including those of bad reduction. We study the multiplicity of this representation, the ambiguity introduced by restricting the set of primes, and the converse construction of an abelian variety from a cuspidal system of eigenvalues.

Over $\Q$ the modularity theorem is due to Wiles, Taylor--Wiles and Breuil--Conrad--Diamond--Taylor \cite{BCDT}. Modularity over all real quadratic fields was proved by Freitas, Le Hung and Siksek \cite{FLHS}, and over totally real cubic fields by Derickx, Najman and Siksek \cite{DNS}. Thorne \cite[\S2]{Th} formulates the problem in ordinary cohomology for a field of arbitrary signature. In this setting a single diagonal positive scalar is divided out at infinity. This convention affects the dimensions outside the bottom degree.

Two issues are logically distinct. A comparison theorem can exclude all but one candidate without establishing the existence of any candidate. Conversely, existence of a cuspidal representation does not by itself compute the dimension of a generalized eigenspace in ordinary cohomology. We give separate hypotheses for these issues. In particular, the bounds for incomplete prime data over totally real and CM fields do not require the general modularity conjecture.

\subsection{Notation}
Put $G=\GL_2$, $G_f=G(\Af)$ and $G_\infty=G(K\otimes_\Q\R)$. A \emph{weight-two representation} in this paper is a unitary cuspidal automorphic representation $\tau$ of $G(\A)$ with the infinitesimal character of the trivial representation at every infinite place. We allow nontrivial central character. If $\{\alpha_v,\beta_v\}$ is the unitary-normalized Satake multiset of $\tau_v$, set
\[
       a_v(\tau)=q_v^{1/2}(\alpha_v+\beta_v).
\]

\subsection{Cohomological modularity}
Let $(r,s)$ be the signature of $K$, so that $s$ counts pairs of complex embeddings. Use the quotient of Thorne \cite[\S2]{Th},
\begin{equation}\label{space}
 U_\infty=\R_{>0}^{\rm diag}
  \Bigl(\prod_{v\ {\rm real}}\SO(2)\times\prod_{v\ {\rm complex}}\U(2)\Bigr),
 \qquad Y_U=G(K)\backslash G(\A)/(U U_\infty).
\end{equation}
Here $U$ ranges over compact open subgroups of $G_f$. All cohomology of $Y_U$ is ordinary singular cohomology unless otherwise indicated. Put
$\mathcal A^q_K=\varinjlim_U H^q(Y_U,\Q)$, with pullback as transition map. An element $g\in G_f$ acts by pullback along $Y_{gUg^{-1}}\to Y_U$, $[x]\mapsto[xg]$. Write $\Delta=\{\pm1\}^r$ for the group of real components acting by reflections. A superscript $\eps$ denotes the eigenspace for a character $\eps$ of $\Delta$.

Fix a finite exceptional set $S$ containing the primes of bad reduction and every prime where $U$ does not have a separate full factor $G(\OO_v)$. For $v\notin S$ let $T_v$ be the double coset of $\diag(\varpi_v,1)$ with $G(\OO_v)$ of volume one. Define
\[
 \HH^q_U(E;\Sigma,S)=
 \bigcap_{v\in\Sigma\setminus S}\ker\bigl(T_v-a_v(E)\mid H^q(Y_U,\Q)\bigr).
\]
The generalized version takes the union over positive powers in each kernel before intersecting. No determinant operators are imposed. For the set of all finite places write $\HH^q_U(E)$, with independence of $S$ as in Theorem~\ref{t:coho}.

For $v$ finite, write $D_v(E)$ for the Frobenius-semisimplified Weil--Deligne representation of degree-one \'etale cohomology, with the conventions in \Sref{s:inputs}. The finite representation in the modularity conjecture is
\begin{equation}\label{Erep}
          \pi(E)=\bigotimes_{v<\infty}'
          \rec_v^{-1}\bigl(D_v(E)\otimes|\cdot|_v^{1/2}\bigr).
\end{equation}
Write $\N_E$ for the conductor, $b=r+s$ and $D_K=r+2s-1$. For a nonzero ideal $\mm$, $U_0(\mm)\subset G(\widehat{\OK})$ imposes $c\equiv0\bmod\mm$ on the bottom row $(c,d)$ and $U_1(\mm)$ also imposes $d\equiv1\bmod\mm$.

\begin{mainthm}[Modularity of elliptic curves over number fields]\label{t:coho}
Assume degree-one modularity \Mhyp\ for $E$. Then the generalized space for all finite primes equals $\HH^q_U(E)$ and is independent of $S$. Its complexification is cuspidal. For every real sign $\eps$ there is a $G_f$-equivariant isomorphism
\begin{equation}\label{tower}
 \biggl(\varinjlim_U\HH^{b+j}_U(E)^\eps\biggr)\otimes_\Q\C
     \simeq\pi(E)^{\oplus\binom{D_K}{j}} .
\end{equation}
For $i=0,1$ one has
\begin{equation}\label{level}
 \sum_q\dim_\Q\HH^q_{U_i(\mm)}(E)^\eps\,t^q
   = t^b(1+t)^{D_K}
     \prod_{v<\infty}\max\{0,1+\ord_v\mm-\ord_v\N_E\}.
\end{equation}
With \Ghyp\ as well, the same conclusions hold for any $\Sigma$ with $\delta>1/2$ as defined in \eqref{density}.
\end{mainthm}

We take binomial coefficients outside their usual range to be zero. The factor $(1+t)^{D_K}$ incorporates the quotient by the single diagonal scalar in \eqref{space}. Theorem~\ref{t:coho} implies both of the following formulations, with no hypothesis on the signature.

\begin{cor}[Jack Thorne's modularity conjectures for elliptic curves, {\cite[Conjs.~2.5 and 2.6]{Th}}]\label{th:thorne}
Under \Mhyp\ for $E$, there is a nonzero class in $H^b(Y_{U_1(\N_E)},\Q)$ on which $T_v$ acts by $q_v+1-\#\widetilde E(k_v)$ for all $v\nmid\N_E$. There is a $G_f$-equivariant injection
\[
                 \pi(E)\ \lhook\joinrel\longrightarrow\
                 \mathcal A^b_K\otimes_\Q\C .
\]
Each sign gives a rational line at the conductor and a rational model of $\pi(E)$ in the tower.
\end{cor}

\subsection{The converse and the coefficient field}
For $\pi$ of weight two and trivial central character let $F$ be the field generated by the $a_v(\pi)$ after removing sufficiently many exceptional places. Its stabilization is proved in \Sref{s:converse}. Write $f=[F:\Q]$ and $\N_\pi$ for the conductor of $\pi$.

\begin{mainthm}[Generalized Eichler--Shimura correspondence in weight two]\label{t:inverse}
Assume the marked weight-one correspondence \Whyp\ and \Mhyp\ for the simple abelian variety it supplies. There is a $K$-simple abelian variety $A$ unique up to $K$-isogeny with the following properties. Its rational endomorphism algebra over $K$ has centre identified with the totally real field $F$. For some $d\in\{1,2\}$,
\[
 \dim A=df,\qquad [\End_K^0(A):F]=d^2,\qquad
 \N_A=\N_\pi^{\,df}.
\]
For each embedding $\sigma:F\hookrightarrow\C$ let $\pi^\sigma$ be the conjugate defined in \Sref{s:converse}. At every finite place,
\begin{equation}\label{wd-converse}
 D_v(A)\simeq
 \bigoplus_{\sigma:F\hookrightarrow\C}
  \bigl(\rec_v(\pi^\sigma_v)\otimes|\cdot|_v^{-1/2}\bigr)^{\oplus d}.
\end{equation}
If $d=2$, the endomorphism algebra is a totally indefinite quaternion division algebra over $F$, $K$ has no real place, and $A$ has potentially good reduction everywhere. A nonzero monodromy operator at any finite place of $\pi$ forces $d=1$.
\end{mainthm}

\begin{cor}[Guitart--Masdeu--\c{S}eng\"un conjecture for rational weight-two newforms]\label{th:gms}
Under the assumptions of Theorem~\ref{t:inverse}, let $\pi$ have rational Hecke traces almost everywhere. Then either $A$ is an elliptic curve of conductor $\N_\pi$ with $\End_K(A)=\Z$, or $A$ is a fake elliptic curve of conductor $\N_\pi^2$. With $d=1$ or $2$ respectively,
\[
 L_f(A,z)=L_f(\pi,z-\tfrac12)^d,\qquad
 \#\widetilde A(k_v)=(1+q_v-a_v(\pi))^d\quad(v\nmid\N_\pi).
\]
A real place of $K$ or a conductor exponent one rules out the surface.
\end{cor}
Here $L_f$ denotes the finite Euler product. This is the alternative of \cite[Conj.~1.1]{GMS} in the trivial-character cuspidal formulation. Compare the point counts in \cite[Conj.~4.1]{SS} and the description for general Hecke fields in \cite[\S1]{Bi}. The corollary concerns existence and local factors, without a claim about the separate period uniformization conjecture.

\subsection{Incomplete prime data}
For a set $\Sigma$ of finite places, let $\trset(E,\Sigma)$ consist of the isomorphism classes of weight-two cuspidal $\tau$, of arbitrary central character, with $a_v(\tau)=a_v(E)$ for all but finitely many $v\in\Sigma$.

Let $M/K$ be the field of definition of the geometric endomorphisms of $E$, and let $P$ be the set of primes splitting completely in $M/K$. Write $e=[M:K]$. Thus $e=1$ without complex multiplication and $e=2$ in the geometric complex multiplication case. In the latter case the Galois action on the imaginary quadratic endomorphism algebra is nontrivial by the hypothesis on $\End_K(E)$. Define
\begin{equation}\label{density}
 \delta=\limsup_{x\to\infty}
 \frac{\#\{v\in\Sigma\cap P:q_v\le x\}}{\#\{v\in P:q_v\le x\}}
 = e\,\de(\Sigma\cap P),
\end{equation}
where $\de$ denotes upper natural density among all prime ideals of $K$. The equality follows from Chebotarev.

\begin{mainthm}[Sharp bound for incomplete Hecke data]\label{t:count}
Assume weak Galois attachment \Ghyp\ of \Sref{s:inputs}. If $\delta>0$, then
\begin{equation}\label{count}
             \#\trset(E,\Sigma)\ \le\ \lfloor\delta^{-1}\rfloor .
\end{equation}
There is at most one candidate if $\delta>1/2$. In that case the surviving representation, if any, has the prescribed traces at almost all primes of $K$. The same conclusion holds under the respective sufficient conditions
\[
 \de(\Sigma)>1/2\quad(e=1),\qquad
 \de(\Sigma)>3/4\quad(e=2).
\]
The bound \eqref{count} is attained for every $0<\delta\le 1$ in both cases, and both strict density thresholds are sharp. These sharpness statements already hold over $\Q$.
\end{mainthm}

The hypothesis \Ghyp\ holds for totally real and CM fields. Theorem~\ref{t:count} bounds the number of distinct systems, with no bound on the multiplicity of their oldforms as the level varies. For tests given by a union of Frobenius classes, Theorem~\ref{t:finite} gives an exact count by a finite abelian quotient, and Corollary~\ref{c:inert} below treats the remaining inert case under the polynomial version of \Ghyp. In \Sref{s:joint} we prove a more precise formula for the density of simultaneous agreement of a finite family. The proof uses a single finite quotient of $\Gal(\overline K/M)$ for the entire family. Bounds for pairs alone would not give \eqref{count}. The argument builds on the algebraic Chebotarev theorem of Rajan \cite{Raj,KPR}. For comparisons with strong multiplicity one and degree-one primes see \cite{Wal,Wong,Ram}. The normalization of density in \eqref{density} records the loss of information at primes inert in $M$.

There are two natural ways of allowing exceptions. The set $\trset(E,\Sigma)$ permits finitely many. Write $\trset_0(E,\Sigma)$ for the set in which the primes of disagreement in $\Sigma$ may have natural density zero among all primes. For a finite extension $N/K$ write $\operatorname{Spl}(N/K)$ for the primes of $K$ splitting completely in $N$.

\begin{mainthm}[Classification up to density-zero error]\label{t:maximal}
Suppose $\delta>0$. There is a unique largest finite Galois extension $N_\Sigma/K$ containing $M$ with $N_\Sigma/M$ abelian and
\begin{equation}\label{almostsplit}
        \de\bigl((\Sigma\cap P)\setminus\operatorname{Spl}(N_\Sigma/K)\bigr)=0 .
\end{equation}
Assume \Ghyp. When $e=1$ suppose also that a weight-two cuspidal representation matches $E$ at almost all primes. Then $\trset_0(E,\Sigma)$ is parametrized by the characters of $\Gal(N_\Sigma/M)$, after choosing one CM character when $e=2$. In particular
\[
  \#\trset(E,\Sigma)\le\#\trset_0(E,\Sigma)
       =[N_\Sigma:M]\le\lfloor 1/\delta\rfloor.
\]
If the relative density in \eqref{density} exists and equals $1/n$, equality $\#\trset_0(E,\Sigma)=n$ holds exactly when $\Sigma\cap P$ agrees up to density zero with $\operatorname{Spl}(N/K)$ for such an extension of degree $n$ over $M$.
\end{mainthm}

The distinction between the two counts is essential even over $\Q$. Proposition~\ref{p:exceptional} gives finite character conditions for restoring the discarded tests. Theorem~\ref{t:finite} computes both counts directly for Frobenius conditions.

\subsection{Elliptic curves with the same point counts}
There is a stronger unconditional bound when all the candidates are themselves elliptic curves. Put $F_E=\End_{\overline K}^0(E)$ and $w_E=|\mu(F_E)|$, the number of roots of unity in this field. Thus $w_E=2,4$ or $6$. Denote by $\mathcal I(E,\Sigma)$ the set of $K$-isogeny classes of elliptic curves $E'/K$ with $a_v(E')=a_v(E)$ at all but finitely many $v\in\Sigma$, and use $\mathcal I_0$ for the variant allowing a set of density zero. For $x\ge1$ define
\[
       b_E(x)=\max\{m\in\Z_{\ge1}:m\le x,\ p\mid m\ \Longrightarrow\ p\mid w_E
                     \text{ for every prime }p\}.
\]

\begin{samepage}
\begin{mainthm}[Sharp bound for isogeny classes]\label{t:iso}
Let $E$ be \emph{any} elliptic curve over a number field $K$, now allowing $\End_K(E)\ne\Z$. Define $M,P,\delta$ as in \eqref{density}, so $M=K$ also when all complex multiplications are defined over $K$. For $\delta>0$ one has
\begin{equation}\label{isobound}
          \#\mathcal I(E,\Sigma)\le\#\mathcal I_0(E,\Sigma)
                                     \le b_E(1/\delta).
\end{equation}
For each fixed $E$ and each $0<\delta\le1$ there is a set of tests of relative natural density $\delta$ for which both inequalities are equalities.
\end{mainthm}
\end{samepage}

Except when $F_E=\Q(\sqrt{-3})$, the bound is the largest power of two at most $1/\delta$. In the exceptional case it is the largest number of the form $2^i3^j$ in that range, with $i,j\ge0$. The exact formula in \Sref{s:isogeny} uses the action on geometric homomorphisms. Compare the potential isogeny criterion in \cite[Thm.~1.1]{KPR} in the absence of CM and the local-global problem for quadratic twists in \cite[Thm.~1.1]{Fit}. Here the traces are prescribed simultaneously for the entire family on a common set of tests.

\subsection{Scope of the inputs}
Theorems~\ref{t:coho} and \ref{t:inverse} are conditional deductions from the precise mathematical statements in \Sref{s:inputs}. The arithmetic existence assertions are credited to the anonymous authors of \gln\ \cite{gln}. We do not claim an independent verification of their formal definitions. The automorphic comparison for a given representation in \Sref{s:abel} is unconditional over any number field. In particular, for finite abelian extensions it determines which Frobenius classes isolate a given cuspidal system without any Galois attachment hypothesis.

\section{Normalizations and arithmetic hypotheses}\label{s:inputs}

We use geometric Frobenius $\Fr_v$ on cohomology and arithmetic Frobenius $F_v=\Fr_v^{-1}$ on the covariant Tate module. Normalize $|\Fr_v|_v=q_v^{-1}$ on the Weil group. Fix identifications $\iota_\ell:\lbar\simeq\C$. For an abelian variety $A/K$ put
\[
 V_\ell(A)=T_\ell A\otimes_{\Z_\ell}\lbar,\qquad
 D_v(A)=\iota_\ell\WD_v(V_\ell(A)^\vee)^{\Fss}
 \quad(\ell\nmid q_v).
\]
We have $V_\ell(A)^\vee=H^1_{\et}(A_{\overline K},\lbar)$. On the dual, $\Fr_v$ has the same characteristic polynomial as $F_v$ on $V_\ell(A)$. Frobenius semisimplification retains the nilpotent monodromy operator. We use the local correspondence of \cite{BH} with twists, central characters and local factors in the normalization of \cite[pp.~649--650]{Th}.

\subsection{Weak Galois attachment}
Write $\Gamma=\Gal(\overline K/K)$ and use $\Gamma_L$ for the absolute Galois group of an extension $L\subset\overline K$. Fix a prime $\ell$. For $\delta>0$ we use the following trace condition. The inert-prime comparison in \Sref{s:inert} also prescribes the determinant.

\medskip
\noindent\textbf{\Ghyp.} For each weight-two $\tau$ there exists a continuous semisimple two-dimensional representation $R_\tau$ of $\Gamma$, defined over a finite extension of $\Q_\ell$ and unramified almost everywhere, such that
\begin{equation}\label{weak}
     \iota_\ell\tr R_\tau(F_v)=a_v(\tau)
                    \quad\text{for almost all }v .
\end{equation}
\smallskip

We require neither irreducibility nor compatibility at ramified places in \Ghyp. When $K$ is totally real or CM, \Ghyp\ is a theorem. Apply Scholze \cite[Cor.~V.4.2]{Sch} to the regular $L$-algebraic representation $\tau|\det|^{-1/2}$. Its Satake roots are $q_v^{1/2}\alpha_v,q_v^{1/2}\beta_v$. Scholze uses geometric Frobenius. Taking the dual gives \eqref{weak} in the arithmetic convention. A continuous representation of a profinite group into $\GL_n(\lbar)$ can be defined over a finite coefficient extension. Indeed, the inverse images of the matrix groups over the countably many finite subextensions are closed subgroups covering the profinite group. By Baire one is open, and the entries at finitely many coset representatives suffice to enlarge the field.

\subsection{Degree-one modularity and the marked correspondence}
We record the exact classical hypotheses used from \cite{gln}. Appendix~\ref{app:gln} gives their locations in the formal statements. In the applications a hypothesis for a single variety or system only concerns that object.

\medskip
\noindent\textbf{\Mhyp.} For $A/K$ of dimension $g>0$ there is an isobaric sum $\Pi_A$ of rank $2g$ with the following properties.
\begin{enumerate}
\item Its parameter at every finite place $v$ is $D_v(A)$ for each $\ell\nmid q_v$, with the same global family for all auxiliary primes.
\item Its cuspidal summands are unitary after twisting by $|\det|^{1/2}$, and the sum is cuspidal if $V_\ell(A)$ is absolutely irreducible.
\item In the elliptic cuspidal case the infinitesimal parameters of the twisted representation are $\{1/2,-1/2\}$ at each embedding, including both embeddings over a complex place.
\end{enumerate}

\noindent\textbf{\Whyp.} A weight-two representation $\pi$ corresponds, up to marked $K$-isogeny, to a $K$-simple abelian variety $A$ with a marking of the centre $F_0$ of $D=\End_K^0(A)$ by an embedding $\varphi:F_0\hookrightarrow\C$. Put $[D:F_0]=d^2$. We use three properties of the correspondence.
\begin{enumerate}
\item For every field $B\subset\C$, the traces $a_v(\pi)$ belong to $B$ almost everywhere if and only if $\varphi(F_0)\subset B$. The centre is totally real or CM.
\item The index $d$ divides $2$, $\dim A=d[F_0:\Q]$, and $2d$ divides $2$ if $K$ has a real place.
\item There are polynomials $P_v(X)\in F_0[X]$ at almost all primes, with
\[
 \varphi(P_v)(X)=(X-\sqrt{q_v}\alpha_v)(X-\sqrt{q_v}\beta_v).
\]
For any $\ell$ and any embedding $\lambda:F_0\hookrightarrow\lbar$, the $\lambda$-eigenspace in $V_\ell(A)$ is the sum of $d$ copies of an absolutely irreducible two-dimensional representation $W_\lambda$. Its arithmetic Frobenius polynomial at almost every $v$ is $\lambda(P_v)$.
\end{enumerate}

In particular \Whyp\ for all weight-two representations implies \Ghyp\ by taking $\lambda=\iota_\ell^{-1}\varphi$. The reverse implication is not used. No general zero-free region or rank conjecture enters the arguments.

\subsection{The elliptic specialization}\label{s:ell}
For an elliptic curve with $\End_K(E)=\Z$, Faltings' semisimplicity and homomorphism theorems \cite{Fa} give
\[
        \End_\Gamma V_\ell(E)=\End_K(E)\otimes_\Z\lbar=\lbar .
\]
For clarity, the image algebra on the rational Tate module is finite dimensional and semisimple, since the module is faithful and semisimple. This property persists under scalar extension in characteristic zero. The commutant is defined by the finitely many linear equations of commuting with a basis of the image algebra. It therefore also extends by scalars. Any nontrivial summand over $\lbar$ would give a nonscalar projection. This proves absolute irreducibility, including when $E$ has geometric complex multiplication defined only over $M$.

Under \Mhyp\ the representation $\pi_E=\Pi_E|\det|^{1/2}$ is consequently cuspidal of weight two, with finite part \eqref{Erep}. At good reduction the geometric Frobenius polynomial on degree-one cohomology is $X^2-a_v(E)X+q_v$. The half-norm twist divides its roots by $\sqrt{q_v}$. The resulting pair has product one and sum $a_v(E)/\sqrt{q_v}$. The central character is trivial locally away from a finite set. It is trivial everywhere, since $K^\times$ is dense in the product at the remaining places by weak approximation.

\begin{lemma}\label{lem:bad}
Let $D_v(E)=(r_v,N_v)$ on a space $V$, and let $I_v$ denote inertia. Then
\begin{align}
 P_v(E,X)&=\det(1-Xr_v(\Fr_v)\mid(\ker N_v)^{I_v}), \label{pe}\\
 a(r_v,N_v)&=2-\dim(\ker N_v)^{I_v}+\Sw(r_v).\label{cond}
\end{align}
Under \Mhyp, the conductor exponent of $\pi_{E,v}$ is $\ord_v\N_E$ and
$L(z-\tfrac12,\pi_{E,v})=P_v(E,q_v^{-z})^{-1}$.
\end{lemma}
\begin{proof}
The inertia exponential on an open subgroup has fixed space $\ker N_v$. The remaining inertia action is through the finite Weil inertia image. The correction to the Artin conductor of $r_v$ is $\dim V^{I_v}-\dim(\ker N_v)^{I_v}$, giving \eqref{cond} by the Weil--Deligne formulas \cite[\S8]{Del}. Unramified twisting leaves this exponent unchanged. The local Langlands correspondence preserves the Euler and epsilon factors, and the epsilon exponent is in the newvector normalization of \cite[Thm.~1.2.1]{Sc}. The shift by $-1/2$ cancels the twist.
\end{proof}

For any two-dimensional parameter with determinant trivial on inertia, conductor exponent one implies $N_v\ne0$. Indeed, if $N_v=0$, finite inertia acting with a fixed line acts trivially by semisimplicity and determinant one. Hence its conductor exponent is either zero or at least two. If $N_v\ne0$, finite inertia commutes with a single Jordan block, so it is scalar. In particular split and nonsplit multiplicative reduction give $1-X$ and $1+X$ respectively in \eqref{pe}, both with exponent one \cite[Ch.~V]{Si}.

\section{Trace comparison on abelian Frobenius classes}\label{s:abel}

This section is independent of \Mhyp, \Whyp\ and \Ghyp. Let $L/K$ be finite abelian, $B=\Gal(L/K)$, $X=\widehat B$. Use arithmetic reciprocity for the finite characters, so that $\nu_v(\varpi_v)=\nu(g_v)$ for $g_v=F_v|_L$ at unramified places. Write $\tau\otimes\nu$ for twisting by $\nu\circ\det$. For a unitary cuspidal $\tau$ of rank two put
\[
   X_\tau=\{\nu\in X:\tau\otimes\nu\simeq\tau\},
   \qquad B_\tau=X_\tau^\perp\subset B,\qquad
   u_v(\tau)=q_v^{-1/2}a_v(\tau).
\]
The central character implies $\nu^2=1$ for $\nu\in X_\tau$. If $g_v\notin B_\tau$, twisting the trace gives $u_v(\tau)=0$ at every such unramified place.

\begin{lemma}[Classwise second moment]\label{l:moment}
For two unitary cuspidal representations $\rho,\tau$ of rank two and $g\in B$,
\begin{equation}\label{mom}
 \lim_{x\downarrow1}
 \frac{\displaystyle\sum_{g_v=g}u_v(\rho)\overline{u_v(\tau)}q_v^{-x}}
      {\log(1/(x-1))}
  =\frac1{|B|}\sum_{\substack{\nu\in X\\\rho\otimes\nu\simeq\tau}}
                       \overline{\nu(g)}.
\end{equation}
The sums over primes omit finitely many places including all ramified ones. In particular the self-moment for $\tau$ is $|X_\tau|/|B|$ on $B_\tau$ and zero outside it.
\end{lemma}

\begin{proof}
Use the incomplete Rankin--Selberg functions
$L^S(x,(\rho\otimes\nu)\times\widetilde\tau)$ with a common exceptional set. The simple pole criterion and nonvanishing at one give
\[
 \log L^S(x,(\rho\otimes\nu)\times\widetilde\tau)
 =\mathbf1_{\rho\otimes\nu\simeq\tau}\log(1/(x-1))+O(1)
 \quad(x\downarrow1)
\]
on the branch continued along the real interval from the Euler product. See \cite[Thms.~4.2--4.3 and \S4.3]{Cg}. The omitted factors are finite and nonzero at one for unitary generic local components.

For a Satake pair $\alpha,\beta$ write $p_k=\alpha^k+\beta^k$. The logarithmic Euler expansion has summands
$\nu(g_v)^k p_k(\rho_v)\overline{p_k(\tau_v)}q_v^{-kx}/k$, since the unramified dual has conjugate roots by unitarity. Blomer--Brumley \cite[Thm.~1]{BB} bound the moduli of the roots by $q_v^\theta$ with $\theta=7/64$. The part with $k\ge2$ is bounded uniformly for $x>1$, since
\[
 \sum_{v}\sum_{k\ge2}4q_v^{-k(x-2\theta)}/k
 \ll \sum_v q_v^{-2(1-2\theta)}<\infty.
\]
Absolute convergence of the first powers for $x>1$ also follows by Cauchy--Schwarz from the two self-products. Average the expansion over $\nu$ with weights $\overline{\nu(g)}/|B|$. Character orthogonality gives \eqref{mom}.
\end{proof}

\begin{theorem}[Exact comparison for an abelian extension]\label{t:abel}
Let $C\subset B$ be nonempty. The unitary rank-two cuspidal representations $\rho$ with $a_v(\rho)=a_v(\tau)$ for almost all $v$ with $g_v\in C$ are described as follows.
\begin{enumerate}
\item If $C\cap B_\tau\ne\varnothing$, they are exactly
\begin{equation}\label{abelchars}
  \tau\otimes\chi,\qquad
  \chi\in\widehat B,\quad\chi|_{\langle C\cap B_\tau\rangle}=1,
\end{equation}
modulo $X_\tau$. Their number is $[B_\tau:\langle C\cap B_\tau\rangle]$.
\item If $C\cap B_\tau=\varnothing$, they are precisely those $\rho$ for which $C\cap B_\rho=\varnothing$.
\end{enumerate}
\end{theorem}
\begin{proof}
At $g\in C\cap B_\tau$ the mixed moment equals the positive self-moment of $\tau$. Hence $\rho$ is a twist of $\tau$ by some $\chi\in X$. At each such $g$ the self-moment is positive, so there are infinitely many nonzero traces. Thus $\chi(g)=1$. Conversely, outside $B_\tau$ the original traces vanish identically, and on $C\cap B_\tau$ the twist has no effect. Taking the quotient by the stabilizer gives the index. In the second case the target traces vanish on all selected classes. The self-moment of $\rho$ must vanish there too, and the preliminary observation gives sufficiency.
\end{proof}

\subsection{Proper cuspidal support}
We also need a comparison with normalized induction from two Hecke quasicharacters. Let $\chi_1,\chi_2$ have unitary product and let $u_v=\chi_{1,v}(\varpi_v)+\chi_{2,v}(\varpi_v)$. Assume that $\chi_1/\chi_2$ has infinite order.

\begin{lemma}\label{l:proper}
On no nonempty union of the above Frobenius classes can $u_v=u_v(\tau)$ hold outside a finite set.
\end{lemma}
\begin{proof}
The two absolute values are $q_v^y,q_v^{-y}$ for a real $y$, since the norm-one idele class group is compact. If $y\ne0$, then $|u_v|\ge |q_v^y-q_v^{-y}|$ tends to infinity. This contradicts the finite self-moment in Lemma~\ref{l:moment}, since each class has positive Dirichlet density.

For $y=0$ the mixed moment with $\tau$ is zero on every class. In the proof of the lemma the two factors now have ranks one and two, hence no pole. The self-moment of $u_v$ is $2/|B|$ on each class. Indeed, the two diagonal terms are constant and the mixed terms have zero moment by the nonvanishing at one of the Hecke $L$-functions for $(\chi_1/\chi_2)^{\pm1}\nu$. None of these characters is trivial. Agreement would force the positive self-moment of $u_v$ to equal the zero mixed moment.
\end{proof}

Taking $L=K$ proves uniqueness from the unnormalized traces alone among cuspidal representations and excludes all the indicated proper supports. This special case is the only analytic comparison needed for Theorem~\ref{t:coho} with all good primes. The general case gives the same comparison on abelian classes without attaching Galois representations to the competitors.

\section{Ordinary cohomology and the modularity conjecture}\label{s:coho}

\subsection{Cuspidal supports}
Put $\lieg_\infty=\Lie(G_\infty)_\C$ and
\[
  W^q(\tau_\infty)=H^q(\lieg_\infty,U_\infty;\tau_\infty),
\]
using compact-finite vectors. Franke's comparison \cite[Thm.~18]{Fr} and the decomposition by cuspidal support of Franke--Schwermer \cite[Thm.~1.4]{FS} yield, at level $U$,
\begin{equation}\label{decomp}
 H^q(Y_U,\C)\simeq
   \bigoplus_\tau W^q(\tau_\infty)\otimes\tau_f^U
       \ \oplus\ \bigoplus_{\mathfrak b} H^q_{\mathfrak b,U}.
\end{equation}
Here $\tau$ ranges over weight-two cuspidal representations, taken once by automorphic multiplicity one, and $\mathfrak b$ ranges over proper supports. In particular the latter include residues and derivatives. For the diagonal positive centre in \eqref{space}, see \cite[\S3.2, Thm.~7.6, (7.8)--(7.9)]{GR} with split group and trivial coefficient, and \cite[\S2, (2.3)--(2.5)]{DR}. The infinitesimal character is fixed by the trivial coefficient system, and the central character of a cuspidal contribution is unitary by compactness modulo positive scalars.

The comparison respects real reflections, level changes and the finite adelic action on the tower. At non-neat level choose a neat normal subgroup of finite index. Cohomology of the finite quotient in characteristic zero is the invariant cohomology, by the finite quotient map and averaging on the pushforward of the constant sheaf. This deals also with torsion stabilizers. Borel--Serre compactification gives finite CW type \cite{BS}.

At an unramified full factor the spherical Hecke action on the first sum of \eqref{decomp} is by $a_v(\tau)$. Indeed the cosets modulo right multiplication by $G(\OO_v)$ are represented by
\[
 \begin{pmatrix}\varpi_v&u\\0&1\end{pmatrix}
 \quad (u\bmod\varpi_v),\qquad
 \begin{pmatrix}1&0\\0&\varpi_v\end{pmatrix}.
\]
In normalized induction their sum on the spherical line is
$q_v q_v^{-1/2}\alpha_v+q_v^{1/2}\beta_v$.

\begin{lemma}\label{l:eis}
For every proper support the generalized spherical eigenvalues at almost all primes are of the form
\[
    q_v^{1/2}\bigl(\chi_{1,v}(\varpi_v)+\chi_{2,v}(\varpi_v)\bigr)
\]
for characters as in Lemma~\ref{l:proper}. The two characters $\chi_i|\cdot|^{-1/2}$ are algebraic.
\end{lemma}
\begin{proof}
The only proper Levi is $\GL_1\times\GL_1$. Write $\chi_1,\chi_2$ for the inducing characters including the evaluation point in normalized induction. Their product is unitary by the central condition. For the infinitesimal ideal of the trivial representation, the Harish--Chandra parameter at each embedding is the unordered pair $\{1/2,-1/2\}$. In normalized induction these are the two inducing differentials, since the modulus character in the transformation law accounts for the half-sum of roots. This is the support constraint of \cite[\S3.2]{GR}. At a complex place one makes this comparison separately at the two embeddings. The ratio has nonzero differential, and subtracting $1/2$ from each entry gives integral exponents $0,-1$, with finite signs allowed at the real places.

For completeness, let $\sum_{j\ge-m}F_j(z-z_0)^j$ be the Laurent expansion of an Eisenstein family in the single relative parameter. Average its section at a full local factor. This commutes with meromorphic continuation. The spherical eigenvalue $\lambda_v(z)$ is holomorphic there and has the stated value at $z_0$. Comparing coefficients gives
\[
 (T_v-\lambda_v(z_0))F_j
   =\sum_{a=1}^{j+m}\frac{\lambda_v^{(a)}(z_0)}{a!}\,F_{j-a}.
\]
It follows from the description of the support by values, residues and derivatives that $T_v-\lambda_v(z_0)$ is locally nilpotent there. Relative cochains have finite-dimensional source, so the same assertion holds on cochains and then on cohomology.
\end{proof}

Consequently an eigencondition at even one prime with different scalar kills the entire generalized intersection on that support. Different supports can be excluded by different primes. In particular, if the target is a weight-two cuspidal $\pi$ and one tests all good primes, Theorem~\ref{t:abel} for the trivial extension and Lemma~\ref{l:proper} isolate exactly
\begin{equation}\label{isolated}
              W^q(\pi_\infty)\otimes\pi_f^U .
\end{equation}
The generalized and ordinary intersections coincide. For tests on abelian classes the same proof gives the direct sum over Theorem~\ref{t:abel}, with the level condition and any individual tests imposed. When the character group is unramified at all tested places, the twist equalities in that theorem hold at every tested unramified prime.

\subsection{Grading and components}
For a weight-two $\tau$, each embedding has dominant infinitesimal parameter $(1/2,-1/2)$. Subtracting the half-sum of positive roots gives highest weight zero. The cuspidal cohomological criterion \cite[Thm.~6.3, Rem.~6.5]{GR} gives the essentially tempered modules. Temporarily put $K_v^+=\R_{>0}\SO(2)$ at real places and $K_v^+=\R_{>0}\U(2)$ at complex places. The split formulas in \cite[\S5.5, p.~18]{GR} give
\[
 \sum_j\dim H^j(\lieg_v,K_v^+;\tau_v)t^j
 =\begin{cases}2t& v\ \text{real},\\ t(1+t)& v\ \text{complex}.\end{cases}
\]
At a real place the weight-two discrete series of the full group is isomorphic to its twist by $\sgn\circ\det$. An intertwiner commutes with the Lie algebra and $K_v^+$, hence acts on relative cochains by postcomposition. Postcomposition commutes with the reflection on the tangent exterior power and anticommutes with the reflection on coefficients. It therefore interchanges the two sign eigenspaces. Thus each real sign contributes $t$.

The quotient by the single positive scalar in \eqref{space} leaves central tangent space
\[
        \mathfrak a=(\R^{r+s}/\R(1,\ldots,1))\otimes_\R\C .
\]
The Lie algebra splits by $X\mapsto\tfrac12\tr(X)I$. The central differential on the coefficients vanishes by the infinitesimal character, and brackets involving the centre vanish. The extra positive scalars act trivially on the cochains. Hence the relative complex is the tensor product of the local complexes above with $(\bigwedge^\bullet\mathfrak a^*,0)$. The reflections act trivially on this last factor. K\"unneth gives
\begin{equation}\label{grade}
 \sum_q\dim W^q(\tau_\infty)^\eps t^q
    = t^r\,t^s(1+t)^s(1+t)^{r+s-1}=t^b(1+t)^{D_K}.
\end{equation}

\subsection{Rational descent and levels}
\begin{proof}[Proof of Theorem~\ref{t:coho}]
First take all good primes. Apply \eqref{isolated} to the representation $\pi_E$ of \Sref{s:ell}. Finite-dimensionality implies that any intersection of kernels is the intersection of a finite subfamily. Generalized kernels stabilize by the dimension bound. Thus these operations commute with scalar extension, as does the rational sign projector $2^{-r}\sum_{\eta\in\Delta}\eps(\eta)\eta$. This proves equality over $\Q$ and independence of the exceptional set, since $\pi_E$ has the required trace at every good prime. For a translation or a change of level enlarge $S$ by finitely many primes. Smoothness gives $\bigcup_U\pi_{E,f}^U=\pi_{E,f}$, and \eqref{grade} gives \eqref{tower}.

At fixed level the projector onto the intersection can also be taken over $\Q$. For each of finitely many operators cutting it out, write its minimal polynomial as $(X-a_v(E))^{m}g(X)$ with $g(a_v(E))\ne0$. If $m=0$ the intersection vanishes. Otherwise use a polynomial congruent to one modulo the first factor and zero modulo $g$, and multiply the resulting commuting idempotents. This gives no effective bound on the largest prime needed.

Write $K_i(m)$ for the local factor of $U_i$ at exponent $m$. For an infinite-dimensional irreducible generic representation $\tau_v$ of conductor exponent $c$, Casselman's theorem \cite[Thm.~1.2.1]{Sc} gives
\begin{equation}\label{cass}
                 \dim\tau_v^{K_1(m)}=\max(0,1+m-c).
\end{equation}
The notation $K_2(m)$ in that reference corresponds to $K_1(m)$ here. For $m>0$ an element of $K_0(m)$ has unit lower right entry. Dividing by that scalar shows that the two invariant spaces coincide if the central character is trivial on the local units. The subgroups agree for $m=0$. Thus \eqref{level} follows by Lemma~\ref{lem:bad} and the restricted tensor product. The incomplete-prime assertion follows from Proposition~\ref{p:sparse} below.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{th:thorne}]
Set $\mm=\N_E$ and take the coefficient of $t^b$ in \eqref{level}. The resulting rational line supplies the eigenclass. At the same degree \eqref{tower} identifies the complexification of the rational submodule in each sign with $\pi(E)$. The inclusion of that submodule gives the asserted injection.
\end{proof}

\section{Joint agreement of Frobenius traces}\label{s:count}

Fix $\ell$ and put $V=V_\ell(E)$. Our comparison in this section applies to any continuous semisimple two-dimensional $\ell$-adic representation $R$ of $\Gamma$, defined over a finite extension of $\Q_\ell$ and unramified almost everywhere. Denote by $S_R$ the primes of good reduction away from $\ell$ and the ramification of $R$ with
$\tr R(F_v)=\tr V(F_v)$. The group-theoretic argument does not require automorphy.

\subsection{Agreement on a component}
The algebraic Chebotarev theorem \cite[Thm.~3]{Raj}, \cite[Thm.~2.1]{KPR} asserts that for such a representation into a linear algebraic group, the natural density of Frobenius classes in a closed conjugation-stable subvariety equals the fraction of geometric components of the Zariski closure contained in that subvariety. We will use product representations with additional finite quotients. We may extend the coefficient field to define every component.

\begin{lemma}\label{l:coset}
If $\de(S_R\cap P)>0$, there exist an open normal subgroup $H$ of $\Gamma$, contained in $\Gamma_M$, and $g\in\Gamma_M$ such that
\begin{equation}\label{oncoset}
      \tr(R(g)R(h))=\tr(V(g)V(h))\qquad(h\in H).
\end{equation}
If the positive-density set is further constrained by a conjugation-stable condition in a finite quotient of $\Gamma$, one can require the whole coset $gH$ to satisfy that condition.
\end{lemma}
\begin{proof}
Apply algebraic Chebotarev to $(V,R)$ together with $\Gamma/\Gamma_M$ and the additional quotient. Trace equality, triviality in $\Gamma/\Gamma_M$ and the finite condition define a closed conjugation-stable subset. Positive upper density forces it to contain an entire component. Take $H$ to be the preimage of the identity component, and choose $g$ mapping into a component so contained. The image is Zariski dense and meets that component.
\end{proof}

We use independence of matrix coefficients in the following form. If $S_i$ are pairwise nonisomorphic irreducible representations of $H$ over $\lbar$ and $\sum_i\tr(A_i S_i(h))=0$ for every $h\in H$, then all $A_i$ vanish. Indeed the group algebra maps onto $\prod_i\End(S_i)$ by semisimplicity of its finite-dimensional image on $\bigoplus_i S_i$ and the split Artin--Wedderburn theorem. Apply nondegeneracy of the matrix trace pairing. Semisimplicity persists upon restriction to $H$. Indeed, in an irreducible $\Gamma$-module the translates of an irreducible $H$-submodule span the module and remain irreducible by normality.

\begin{prop}\label{p:forms}
Suppose $\de(S_R\cap P)>0$. Then $R$ is absolutely irreducible and has one of the following descriptions.
\begin{enumerate}
\item If $e=1$, then $R\simeq V\otimes\xi$ for a unique finite-order character $\xi$ of $\Gamma$.
\item If $e=2$, fix one character $\alpha$ of $V|_{\Gamma_M}$ and an element $c\in\Gamma\setminus\Gamma_M$. With $\alpha^c(x)=\alpha(c^{-1}xc)$,
\[
 V\simeq\ind_{\Gamma_M}^{\Gamma}\alpha,\qquad
 R\simeq\ind_{\Gamma_M}^{\Gamma}(\alpha\xi)
\]
for a unique finite-order character $\xi$ of $\Gamma_M$ relative to this choice of $\alpha$.
\end{enumerate}
\end{prop}
\begin{proof}
If $e=1$, the restriction $V|_H$ stays absolutely irreducible by Faltings over the fixed field of $H$. The right side of \eqref{oncoset} is a nonzero matrix coefficient in the preceding sense, since $V(g)$ is invertible. Hence $V|_H$ occurs in $R|_H$. The dimensions force equality up to isomorphism. The line $\Hom_H(V,R)$ carries a character of $\Gamma/H$ under $f\mapsto R(x)fV(x)^{-1}$. This gives the twist. There is no nontrivial finite self-twist, since its intertwiner would commute with the absolutely irreducible restriction to the kernel of the character.

If $e=2$, the idempotents of the split geometric endomorphism algebra over $\lbar$ give two lines in $V$, with $\Gamma_M$-characters $\alpha,\alpha^c$ exchanged by $c$. On every open subgroup of $\Gamma_M$ the two characters remain distinct. Otherwise the commutant would have dimension four over $\lbar$ whereas Faltings gives dimension two. On $H$ the right side of \eqref{oncoset} is
\[
             \alpha(g)\alpha(h)+\alpha^c(g)\alpha^c(h).
\]
Both coefficients are nonzero. Independence forces both characters to occur in $R|_H$, each once. Their lines are preserved by $\Gamma_M$ and exchanged by $c$, by the conjugation action on the $H$-types. This gives irreducibility and the induced description. The character on the $\alpha|_H$-line differs from $\alpha$ by a character trivial on $H$. Two distinct finite twists of $\alpha$ cannot be conjugate to one another, since $\alpha/\alpha^c$ has infinite order. This proves uniqueness.
\end{proof}

\subsection{The simultaneous density formula}\label{s:joint}

For each $R$ as in Proposition~\ref{p:forms} define an open normal subgroup of $\Gamma$ by
\[
 J_R=\begin{cases}
        \ker\xi & e=1,\\
        \ker\xi\cap\ker\xi^c\ \subset\Gamma_M & e=2 .
      \end{cases}
\]
In the second case conjugation by $c$ exchanges the two kernels. For a nonempty finite family $\mathcal R$ of pairwise nonisomorphic such representations put
\[
       J=\bigcap_{R\in\mathcal R}J_R,\qquad
       A_{\mathcal R}=\Gamma_M/J,\qquad S_{\mathcal R}=\bigcap_{R\in\mathcal R}S_R .
\]
Here $A_{\mathcal R}$ is finite abelian, even when $\Gamma/J$ is nonabelian.

\begin{theorem}\label{t:joint}
Up to a set of natural density zero, $S_{\mathcal R}\cap P$ consists precisely of the primes splitting completely in the fixed field of $J$. In particular, for $m=|A_{\mathcal R}|$,
\begin{equation}\label{joint}
 d(S_{\mathcal R}\cap P)=\frac{1}{em},\qquad
 d(S_{\mathcal R})=1-\frac1e+\frac{1}{em},\qquad
 |\mathcal R|\le m .
\end{equation}
Equality in the last bound holds exactly when the characters labelling $\mathcal R$ exhaust $\widehat{A_{\mathcal R}}$.
\end{theorem}
\begin{proof}
For a single $R$, equality holds on $J_R$. Suppose that equality on $\Gamma_M\setminus J_R$ contributes positive upper density. Use Lemma~\ref{l:coset} with $\Gamma/J_R$ and require the image to lie in $\Gamma_M/J_R$ outside the identity. We may take $H\subset J_R$. For $e=1$, equation \eqref{oncoset} gives $(1-\xi(g))\tr(V(g)V(h))=0$ identically. The trace function is not identically zero, so $\xi(g)=1$. For $e=2$ the two linearly independent characters on $H$ give
\[
     \alpha(g)(1-\xi(g))=\alpha^c(g)(1-\xi^c(g))=0 .
\]
In either case $g\in J_R$, a contradiction.

Taking finite intersections preserves the density-zero error. The split density follows by ordinary Chebotarev. If $e=2$ all the induced traces vanish off $\Gamma_M$ since the two lines are interchanged. Finally the distinct representations give distinct characters of $\Gamma_M$ trivial on $J$ by Proposition~\ref{p:forms}. The character group has order $m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:count}, upper bound]
Apply \Ghyp\ to a nonempty finite subset of $\trset(E,\Sigma)$. Isomorphic $R_\tau$ give equality of almost all Hecke traces. By Theorem~\ref{t:abel} with $L=K$, distinct candidates therefore give nonisomorphic representations. Each representation satisfies Proposition~\ref{p:forms}. The simultaneous set contains $\Sigma$ up to a finite set. Thus
\[
              \#\mathcal R\le m\le 1/\delta .
\]
The bound is independent of the chosen finite subset. If $\delta>1/2$, then $m=1$ and every surviving $R_\tau$ is isomorphic to $V$. Equality of traces follows almost everywhere. Finally $\de(\Sigma)\le 1-1/e+\delta/e$, which gives the total-density thresholds. Sharpness is proved in \Sref{s:sharp}.
\end{proof}

\subsection{Comparison inside ordinary cohomology}\label{s:sparse}
\begin{prop}\label{p:sparse}
Assume \Ghyp\ and $\delta>0$. The generalized version of $\HH^q_U(E;\Sigma,S)$ equals the ordinary version and is cuspidal after complexification. In each sign the dimension polynomial is
\begin{equation}\label{sumU}
 t^b(1+t)^{D_K}\sum_{\tau}\dim_\C\tau_f^U ,
\end{equation}
where $\tau\in\trset(E,\Sigma)$ must pass every individual test in $\Sigma\setminus S$ whenever $\tau_f^U\ne0$. If $\delta>1/2$ and a weight-two cuspidal representation has the prescribed traces at all good places outside $S$ and is unramified there, the intersection equals the one using all $v\notin S$.
\end{prop}
\begin{proof}
A surviving proper support in \eqref{decomp} would give two algebraic Hecke characters $\psi_i=\chi_i|\cdot|^{-1/2}$ by Lemma~\ref{l:eis}. Their arithmetic $\ell$-adic avatars \cite[p.~8, Lemma~1]{Avatar} have sum of traces
\[
 \psi_{1,v}(\varpi_v)+\psi_{2,v}(\varpi_v)
       =\sqrt{q_v}\bigl(\chi_{1,v}(\varpi_v)+\chi_{2,v}(\varpi_v)\bigr)
\]
after transport at almost every prime. Their direct sum would satisfy the hypothesis of Proposition~\ref{p:forms}, contradicting reducibility. The remaining spherical actions are scalar, giving \eqref{sumU} by \eqref{grade}. The last assertion follows by uniqueness in Theorem~\ref{t:count} and the stated local matching.
\end{proof}

Under \Mhyp\ for $E$, the local condition holds for $\pi_E$ by \Sref{s:ell}. This completes Theorem~\ref{t:coho}. Without \Mhyp, the conclusion for $\delta>1/2$ still implies that a single nonzero generalized class with the selected traces forces the existence of a weight-two cuspidal representation matching $E$ almost everywhere. Taking a $U_1$-level with invariants by \eqref{cass} and using the rational kernel argument then gives Thorne's Conjecture~2.5 for that curve. This deduction uses no ramified compatibility.

\section{Frobenius sets, sharpness and examples}\label{s:cheb}

The joint density formula admits an exact finite-group version for Frobenius conditions. We count global representations up to isomorphism, allowing a finite exceptional set as in the definition of $\trset(E,\Sigma)$. The resulting number need not be the dimension at a prescribed level.

\begin{lemma}\label{l:realize}
If $e=1$ and a weight-two representation $\pi_E$ matches $E$ almost everywhere, every finite twist $V\otimes\xi$ in Proposition~\ref{p:forms} has matching weight-two representation $\pi_E\otimes\xi$. If $e=2$, every $\ind_{\Gamma_M}^{\Gamma}(\alpha\xi)$ in that proposition has a matching weight-two cuspidal representation, without hypothesis \Mhyp.
\end{lemma}
\begin{proof}
In the first case use class field theory and twist by the corresponding finite Hecke character, whose differential at infinity is zero. For the second case the main theorem of complex multiplication over $M$ gives an algebraic Hecke character $\psi$ with arithmetic avatar $\alpha$ \cite[pp.~1, 8]{Avatar}. Choose the complex embedding of its coefficient field corresponding to $\alpha$. At good primes $w$ its values have absolute value $\sqrt{q_w}$. The character $\psi|\cdot|^{1/2}$ is unitary. The quotient $\alpha/\alpha^c$ has infinite order, so $\psi\xi$ is not invariant under the nontrivial element of $\Gal(M/K)$.

Quadratic automorphic induction gives the cuspidal representation
\[
        \tau_\xi=\AI_{M/K}\bigl(\psi\xi|\cdot|^{1/2}\bigr)
\]
and the unramified induction identity \cite[pp.~1--2]{Har}. In particular its arithmetic trace agrees with the induced Galois trace. To check the infinite type, the CM character at each complex place, after the unitary twist, has exponent pair $(1/2,-1/2)$ or the reverse. Its conjugate over $K$ has the complementary pair by the two CM embeddings. Above a real place induction gives the weight-two discrete series, and at a complex place the two characters give the weight-two principal series. Finite twisting on the totally imaginary field $M$ does not change these parameters.
\end{proof}

\subsection{The maximal splitting field of a set of tests}

\begin{proof}[Proof of Theorem~\ref{t:maximal}]
The fields in the assertion include $M$ and are closed under finite composita. Indeed an intersection of finitely many complete splitting conditions gives complete splitting in the compositum. The group over $M$ embeds into a product of abelian groups. If $N$ is one such field, Chebotarev and \eqref{almostsplit} give
\[
                  \delta/e\le 1/[N:K].
\]
A field of largest possible degree therefore contains every other one.

Let $\tau$ be a candidate in $\trset_0(E,\Sigma)$. Deleting a set of density zero leaves the positive upper density of the split tests unchanged. Apply Proposition~\ref{p:forms} to $R_\tau$. By Theorem~\ref{t:joint} the fixed field of $J_{R_\tau}$ satisfies \eqref{almostsplit}, so the character labelling $\tau$ factors through $\Gal(N_\Sigma/M)$. Conversely, for every character of this group Lemma~\ref{l:realize} gives a representation. Its traces match on the split primes of $N_\Sigma/K$ and, if $e=2$, also on all inert primes of $M/K$, up to finitely many exceptions. Distinct characters give distinct representations by Chebotarev, semisimplicity and Proposition~\ref{p:forms}. Theorem~\ref{t:abel} for $L=K$ gives uniqueness for each label.

If the relative density is $1/n$ and there are $n$ labels, both sets in \eqref{almostsplit} have density $1/(en)$. The reverse difference then has density zero as well. Conversely, a field of degree $n$ over $M$ with the asserted splitting property is contained in $N_\Sigma$ and attains the degree bound.
\end{proof}

For either value of $e$, nonemptiness of $\trset_0(E,\Sigma)$ suffices in place of the existence assumption. Indeed for $e=1$ untwisting the representation associated with any one label gives a match at almost all primes of $K$, and for $e=2$ Lemma~\ref{l:realize} supplies it.

\subsection{Restoring exceptional primes}\label{s:restore}

Put $A_\Sigma=\Gal(N_\Sigma/M)$. At each tested split prime outside a finite set choose a lift $h_v\in\Gamma_M$ of arithmetic Frobenius and let $x_v$ be its image in $A_\Sigma$. Write $x^c$ for the involution of $A_\Sigma$ induced by conjugation by $c$ in the CM case. The following conditions use only finitely many labels in this group. Determining whether a given label occurs infinitely often need not be effective for a general set $\Sigma$.

\begin{prop}[Passage from density-zero to finite error]\label{p:exceptional}
Under the assumptions of Theorem~\ref{t:maximal} the following rules select $\trset(E,\Sigma)$ inside $\widehat{A_\Sigma}$.
\begin{enumerate}
\item If $e=1$, retain $\xi$ exactly when $\xi(x)=1$ for every $x$ occurring infinitely often as $x_v$ with $a_v(E)\ne0$.
\item If $e=2$, set $r_v=\alpha^c(h_v)/\alpha(h_v)$, and let $\mathcal U$ consist of roots of unity of orders $1,2,3,4,6$. For every pair $(x,r)\in A_\Sigma\times\mathcal U$ occurring infinitely often as $(x_v,r_v)$ require
\begin{equation}\label{cmrestore}
                 \xi(x)-1+r\bigl(\xi(x^c)-1\bigr)=0.
\end{equation}
For each $x$ occurring infinitely often with $r_v\notin\mathcal U$ require $\xi(x)=\xi(x^c)=1$.
\end{enumerate}
If the tests have residue degree one, the second rule reduces to $\xi(x)=\xi(x^c)=1$ whenever $x$ occurs infinitely often among the split tests.
\end{prop}
\begin{proof}
The first rule follows by multiplying the trace by $\xi(x_v)$. For the second rule both traces vanish at inert primes. At split primes divide the equality of traces by $\alpha(h_v)$ to get \eqref{cmrestore} with $(x,r)=(x_v,r_v)$. Exchanging the two lines replaces $(x,r)$ by $(x^c,r^{-1})$ and preserves the equation.

The two good Frobenius roots have equal complex absolute value. If the two character values $u=\xi(x)$ and $w=\xi(x^c)$ satisfy the equation, then $|1-u|=|1-w|$, so $w=u$ or $w=u^{-1}$. Unless both are one, this forces $r=-1$ or $r=u$. In particular $r$ is a root of unity. Since
\[
                r_v+r_v^{-1}=a_v(E)^2/q_v-2\in\Q,
\]
such a root gives an integer in $[-2,2]$, hence lies in $\mathcal U$. This proves the rule since there are only finitely many categories. The finite exceptional sets in the comparison can be chosen simultaneously because the character group is finite.

For $q_v=p>3$, membership in $\mathcal U$ would imply $a_v(E)^2=kp$ for some $k\in\{0,1,2,3,4\}$, forcing $a_v(E)=0$. Write $F_{\rm cm}$ for the imaginary quadratic endomorphism algebra. For any rational prime $\ell'\ne p$ splitting in $F_{\rm cm}$, the two idempotents act over $\Q_{\ell'}$ and commute with Frobenius at $v$ since $v$ splits in $M$. Thus $X^2+p$ splits over $\Q_{\ell'}$. By Chebotarev this forces $F_{\rm cm}=\Q(\sqrt{-p})$, since otherwise there exist primes split in the former and inert in the latter. This is possible for at most one $p$. The exceptions are therefore finite.
\end{proof}

\begin{example}[Strict inclusion]
Let $E/\Q$ have no geometric CM. Take all primes split in a quadratic field and adjoin infinitely many inert primes of density zero at which $a_p(E)\ne0$. Such a subsequence exists since the zero traces have density zero, by the component argument of Lemma~\ref{l:coset} and absolute irreducibility on open subgroups. The relative density is $1/2$. The quadratic field realizes the degree bound, so the count with density-zero exceptions is two. The added tests eliminate the quadratic twist from the count with finite exceptions, leaving precisely one.
\end{example}

\subsection{Tests in a finite Galois quotient}

\begin{samepage}
\begin{theorem}[Finite Galois test sets]\label{t:finite}
Assume \Ghyp. If $e=1$, suppose also that $E$ has a matching weight-two cuspidal representation at almost all places. Let $L/K$ be finite Galois and $C$ a conjugation-stable subset of $B=\Gal(L/K)$. Test at the primes $\Sigma_C$ unramified in $L$ with Frobenius in $C$. Put
\[
 B_M=\Gal(LM/M)\ \subset B,\qquad
 Q_C=B_M\big/\bigl([B_M,B_M]\langle C\cap B_M\rangle\bigr),
\]
where the inclusion is by restriction. If $C\cap B_M\ne\varnothing$, then
\begin{equation}\label{chebformula}
                \#\trset(E,\Sigma_C)=\#\trset_0(E,\Sigma_C)=|Q_C|.
\end{equation}
After choosing $\alpha$ when $e=2$, the candidates are parametrized by the characters of $Q_C$.
\end{theorem}
\end{samepage}

\begin{proof}
The image of $\Gamma_M$ in $B$ is $B_M$. The positive density of tested split primes follows from Chebotarev in $LM/K$. By Proposition~\ref{p:forms} each candidate even with density-zero exceptions is labelled by a finite character $\xi$ of $\Gamma_M$. By Theorem~\ref{t:joint}, the inverse image of $C\cap B_M$ in $\Gamma_M$ must lie in $J_R$. Indeed, a failure would be visible in a finite quotient of $\Gamma$ recording $B$, $\Gamma/\Gamma_M$ and $\Gamma/J_R$. The offending conjugacy classes would give positive density of exceptions.

A nonempty fibre of $\Gamma_M\to B_M$ is a coset of $\Gamma_{LM}$. Since the fibre lies in $\ker\xi$, this kernel contains $\Gamma_{LM}$. Thus $\xi$ descends to $B_M$ and kills $C\cap B_M$. Conversely, a character of $Q_C$ pulled back to $\Gamma_M$ is trivial on the indicated inverse image. In the CM case so is its conjugate, since $C$ is conjugation stable in $B$. The formulas of Proposition~\ref{p:forms} therefore give equality at the tested split primes and both traces vanish at inert primes. Lemma~\ref{l:realize} supplies a cuspidal representation. Distinct labels give distinct representations by Chebotarev, semisimplicity and uniqueness of the label. Theorem~\ref{t:abel} for the trivial extension gives uniqueness for a fixed label.
\end{proof}

In particular, if $L/K$ has perfect Galois group and $e=1$, the completely split primes permit at most one candidate even when their density is small.

\begin{example}[A nonabelian splitting condition]\label{ex:s3}
Let $K=\Q$, $E:y^2=x^3+1$ and $L=\Q(\sqrt[3]{2},\zeta_3)$. The automorphism $(x,y)\mapsto(\zeta_3 x,y)$ gives $M=\Q(\zeta_3)$. The cubic $X^3-2$ is irreducible and has nonsquare discriminant $-108$, so $B\simeq S_3$ and $B_M=A_3$. For $C=\{1\}$, formula \eqref{chebformula} gives three cuspidal systems. In contrast, the two characters of $S_3^{\ab}$ give only one twist class of the original system, since the nontrivial one is its quadratic self-twist. The other two systems come from characters of $A_3$. The calculation uses only classical results over $\Q$.
\end{example}

\subsection{Optimality of the counting and recovery bounds}\label{s:sharp}

\begin{proof}[Completion of the proof of Theorem~\ref{t:count}]
Suppose $\pi_E$ exists at almost all primes. For each $n\ge1$ take a cyclic extension $L/K$ of degree $n$ linearly disjoint from $M/K$. For example choose a rational prime $p\equiv1\bmod n$ unramified in the normal closure of $M/\Q$, and take the compositum of $K$ with the degree-$n$ subfield of $\Q(\zeta_p)$. Total ramification at $p$ gives the required disjointness. Let $\Sigma$ contain precisely the primes split completely in $LM$ together with all primes inert in $M/K$ if $e=2$, ignoring ramification. Then
\[
       \delta=1/n,\qquad d(\Sigma)=1-1/e+1/(en).
\]
The $n$ twists by characters of $\Gal(L/K)$ agree at the split primes. At inert primes the trace of $E$ is zero. To see that the twists are distinct, note that in the CM case restriction of the characters to $\Gamma_M$ is injective by disjointness, and Proposition~\ref{p:forms} gives uniqueness in both cases. Thus \eqref{count} is attained. For any prescribed relative density $\delta$ choose $n=\lfloor 1/\delta\rfloor$ and retain a proportion $n\delta$ of the split tests by the enumeration in the proof of Theorem~\ref{t:iso}. This retains all $n$ systems.

For $n=2$ this gives $1/2$ and $3/4$. At a common multiple of the two conductors both systems have invariant vectors by \eqref{cass}. With the finite exceptions removed, they yield different summands in ordinary cohomology. Over $\Q$ the required $\pi_E$ exists by the modularity theorem \cite[Thm.~A and pp.~2--3]{BCDT}. Both endomorphism types occur over $\Q$, so the bounds are sharp without a general modularity hypothesis.
\end{proof}

\begin{example}[The CM endpoint]
For $E_0:y^2=x^3-x$ over $\Q$, $M=\Q(i)$. The twist by $5$ agrees at all good odd primes away from $5$ inert in $\Q(i)$ or split in $\Q(\sqrt5)$. These are three of the four classes in the biquadratic compositum. At $13$ the curve has eight points and $5$ is a nonsquare, giving the traces $6$ and $-6$. Thus the equality case can already be seen for rational coefficients.
\end{example}

\subsection{A count at fixed level}\label{s:275}
Assume \Ghyp. If $e=1$, $\delta>0$ and $\pi_E$ matches $E$ at almost all primes and at every tested place, the representations contributing to \eqref{sumU} are precisely the finite twists $\pi_E\otimes\chi$ with $U$-invariants and
\[
    \chi_v(\varpi_v)=1\qquad
    (v\in\Sigma\setminus S,\ a_v(E)\ne0).
\]
Here we assume $\pi_E$ spherical at the tested places. At such places the local twist is unramified because both parameters are unramified. The assertion follows from Proposition~\ref{p:forms} and trace uniqueness. Only the sum of the selected spaces needs to descend to $\Q$.

For example take $E:y^2+y=x^3-x^2$ over $\Q$. Its invariants are $c_4=16$, $c_6=-152$ and $\Delta_E=-11$. Thus $j=-4096/11$ excludes geometric CM, and $-c_6\equiv9\bmod11$ gives split multiplicative reduction and conductor $11$. By modularity over $\Q$ and \eqref{abelchars}, testing the good primes $p\equiv1\bmod5$ selects the four twists by characters modulo $5$. There is no nontrivial self-twist by Proposition~\ref{p:forms}. The contributions at level $275$ are as follows, in degree one per real sign.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Order of $\chi$ & Number & $c_5(\pi_E\otimes\chi)$ & $U_1$ per twist & $U_0$ per twist\\
\midrule
1&1&0&3&3\\
2&1&2&1&1\\
4&2&2&1&0\\
\midrule
Total&&&6&4\\
\bottomrule
\end{tabular}
\end{center}
Indeed every nontrivial character has conductor $5$. Twisting an unramified two-dimensional parameter gives conductor exponent twice the character exponent. At $11$ there is no conductor change. Formula \eqref{cass} gives the $U_1$ column. The central units act on a twist by $\chi^2$, so the quartic twists have no $U_0$-invariants. Testing all good primes gives dimension three at either level.

\subsection{Tests supported on inert primes}\label{s:inert}

The case $\de(\Sigma)>0$ but $\delta=0$ is possible only when $e=2$. We use the polynomial version $(\mathrm G^+)$ of \Ghyp, which additionally prescribes
\[
     \iota_\ell\det R_\tau(F_v)=q_v\omega_\tau(\varpi_v)
\]
almost everywhere, where $\omega_\tau$ is the central character. Both sources of \Ghyp\ in \Sref{s:inputs} give this stronger assertion. The determinant is used below only to rule out finite projective image.

\begin{lemma}\label{l:zero}
Assume $(\mathrm G^+)$. If the trace of a weight-two $\tau$ vanishes on a set of positive upper density, then $\tau$ has a unique nontrivial quadratic self-twist $\eta$. Up to a set of density zero its vanishing set consists of the primes with $\eta(F_v)=-1$.
\end{lemma}
\begin{proof}
No open subgroup of $\Gamma$ acts on $R_\tau$ by scalars alone. Otherwise there would be a finite Galois extension over which this held. At degree-one primes of norm $p$ splitting completely in that extension, outside finitely many exceptions,
\[
                   a_v(\tau)^2=4p\,\omega_\tau(\varpi_v).
\]
The values $a_v(\tau)$ at almost all primes lie in a single number field. To see this, realize $\tau$ at a fixed level in \eqref{decomp} using \eqref{grade}, and take the image of the rational spherical Hecke algebra in endomorphisms of that finite-dimensional rational cohomology group. Its eigencharacter has finite-dimensional image over $\Q$. The central character has finite order since it is trivial on the connected archimedean group by the infinitesimal character, and factors through a narrow ray class group. Thus a fixed number field would contain $\sqrt p$ for infinitely many rational primes $p$, impossible. Such primes exist by taking rational primes splitting completely in a normal closure over $\Q$.

Apply the component argument of Lemma~\ref{l:coset} to the vanishing of the trace alone. On a coset $gH$ it vanishes identically. An irreducible restriction to $H$ is impossible by matrix-coefficient independence. Hence the restriction is the sum of two distinct characters. Their lines are permuted by $\Gamma$, and $g$ must exchange them by independence. The permutation character with values $\pm1$ defines a quadratic character $\eta$. The diagonal operator with entries $1,-1$ in the line decomposition intertwines $R_\tau$ and $R_\tau\otimes\eta$. Theorem~\ref{t:abel} at the trivial extension now gives $\tau\simeq\tau\otimes\eta$.

All unramified traces off $\ker\eta$ vanish. If a positive upper density of zeros remained in $\ker\eta$, repeat the coset argument inside that kernel and intersect the open subgroup with $H$. The two characters remain distinct on the intersection by the first paragraph, and the coset representative preserves both lines. This contradicts independence. A second distinct quadratic self-twist would contribute another density $1/4$ of zeros inside the first kernel.
\end{proof}

\begin{cor}[Inert Frobenius conditions]\label{c:inert}
Assume $(\mathrm G^+)$ and use the notation of Theorem~\ref{t:finite}. If $C\ne\varnothing$ and $C\cap B_M=\varnothing$, then $M\subset L$. The set $\trset(E,\Sigma_C)$ consists exactly of the weight-two cuspidal representations with a quadratic self-twist factoring through $B$ and taking the value $-1$ throughout $C$. No proper support in \eqref{decomp} contributes to the selected trace space.
\end{cor}
\begin{proof}
If $M$ were not contained in $L$, then $B_M=B$, contrary to the hypotheses. Thus $M\subset L$ and every selected prime is inert in $M$ away from the ramified places. By Lemma~\ref{l:zero} a candidate has a quadratic self-twist. If its quadratic field were not in $L$, Chebotarev in the compositum would give a positive density of selected primes split in that field. The same contradiction holds if its character is $+1$ on any class of $C$. The converse follows by twisting at the selected primes.

For a proper support the two characters in Lemma~\ref{l:eis} have quotient of infinite order. The quotient of their arithmetic avatars also has infinite order, since otherwise a power of the Hecke quotient would be trivial at almost all places and hence everywhere by weak approximation. Vanishing of their sum on a positive density would give a coset on which the quotient is identically $-1$, forcing finite image.
\end{proof}

In particular, for \emph{all} inert primes in $M/K$ the candidate criterion is the self-twist by the character of $M/K$. This last assertion already follows without $(\mathrm G^+)$ from Theorem~\ref{t:abel}, applied to the quadratic extension and the CM induction in Lemma~\ref{l:realize}.

\section{Isogeny classes and restrictions on the character group}\label{s:isogeny}

The first part of Theorem~\ref{t:maximal}, constructing $N_\Sigma$, uses only Chebotarev. We now give an arithmetic interpretation of two quotients of its Galois group. We assume $\delta>0$ throughout and allow $\End_K(E)\ne\Z$ until \Sref{s:det}. In the additional case $M=K$, so $P$ consists of all primes. Put
\[
          H_\Sigma=\Gal(N_\Sigma/K),\qquad A_\Sigma=\Gal(N_\Sigma/M).
\]
For $e=2$ take $c\in H_\Sigma\setminus A_\Sigma$ and set $x^c=c^{-1}xc$. Define
\begin{equation}\label{anti}
 B_\Sigma=
 \begin{cases}
 A_\Sigma/A_\Sigma^2 & F_E=\Q,\\
 A_\Sigma & F_E\ne\Q,\ e=1,\\
 A_\Sigma/\langle c^2,\, xx^c\ (x\in A_\Sigma)\rangle & e=2 .
 \end{cases}
\end{equation}
The last quotient is independent of the choice of $c$ because replacing $c$ by $yc$ multiplies its square by $yy^c$. Conjugation by $c$ induces inversion on this quotient.

\begin{samepage}
\begin{theorem}[Isogeny classes with prescribed traces]\label{t:isoexact}
Without any automorphic hypothesis there is a bijection
\begin{equation}\label{geomlabels}
       \mathcal I_0(E,\Sigma)\ \longleftrightarrow\
                  \Hom(B_\Sigma,\mu(F_E)).
\end{equation}
Every curve on the left is geometrically isogenous to $E$ and has the same rational endomorphism algebra over $K$. Choose an embedding of $F_E$ corresponding to the line $\alpha$ in the CM case. The rules of Proposition~\ref{p:exceptional} select $\mathcal I(E,\Sigma)$ from these labels, with the following convention for CM defined over $K$ itself. Use the second rule with $\alpha^c$ replaced by the other line character $\beta$ and $\xi(x^c)$ replaced by $\xi(x)^{-1}$.
\end{theorem}
\end{samepage}
\begin{proof}
Let $E'$ represent a class on the left and put $R=V_\ell(E')$. By Lemma~\ref{l:coset}, the traces agree on a coset $gH$ inside $\Gamma_M$. On $H$ the module $V$ is absolutely irreducible in the non-CM case, and in the CM case it is a sum of two distinct lines, each preserved by $g$. Both assertions follow from Faltings over the fixed field of $H$. Matrix-coefficient independence as in Proposition~\ref{p:forms} thus gives $R|_H\simeq V|_H$ in all cases, including when $M=K$ and $E$ has CM. Faltings gives an isogeny $u:E\to E'$ over that field.

The space $\Hom^0_{\overline K}(E,E')$ is a right line over $F_E$ generated by $u$. Write
\[
       g(u)=u\circ z(g),\qquad z(gh)=z(g)\,g(z(h)),
                      \qquad z(g)\in F_E^\times .
\]
On $\Gamma_M$ this cocycle is a finite character $\xi$ with values in $\mu(F_E)$, independent of the generator. When $F_E=\Q$, it is quadratic or trivial. If $e=2$, the action outside $\Gamma_M$ is complex conjugation on $F_E$. For a lift of $c$ the cocycle relation gives $\xi^c=\xi^{-1}$ and
\[
                  \xi(c^2)=z(c)\overline{z(c)}=1,
\]
since a positive rational root of unity is one.

Conjugation by $u$ identifies the geometric rational endomorphism algebras equivariantly, since $F_E$ is commutative. Transport of the Tate module action by $u$ multiplies the action on $\Gamma_M$ by $\xi$. In the CM case the two line characters are thus multiplied by $\xi$ and $\xi^{-1}$ after the chosen embedding. The subgroup $\ker\xi$ in $\Gamma_M$ is normal in $\Gamma$. The proof of Theorem~\ref{t:joint} applies directly. On a coset in $\Gamma_M$ where the traces agree identically, each nonzero coefficient in \eqref{oncoset} forces its multiplier to be one. Thus the fixed field of $\ker\xi$ satisfies \eqref{almostsplit} and lies in $N_\Sigma$. This proves that $\xi$ factors through \eqref{anti}.

Equal labels give equal traces on $\Gamma_M$. When $e=2$, both traces vanish on its complement since the two lines are exchanged. Semisimplicity and Faltings now give a $K$-isogeny.

Conversely let $\xi$ be a character on the right of \eqref{geomlabels}, inflated to $A_\Sigma$. If $e=1$ take $z=\xi$. If $e=2$, set $z(x)=z(xc)=\xi(x)$ for $x\in A_\Sigma$. The two relations in \eqref{anti} are exactly those needed for this to be a cocycle of $H_\Sigma$ in $F_E^\times$.

We describe descent up to isogeny explicitly, since the order $\End_{\overline K}(E)$ need not contain all the roots of unity of $F_E$. Put $N=N_\Sigma$ and $X=\operatorname{Res}_{N/K}E_N$. Index the factors of $X_N\simeq\prod_{h\in H_\Sigma}E_N$ by the regular left action, as in the restriction of scalars construction of \cite[\S4]{MRS}. Consider the rational homomorphism $u:E_N\to X_N$ with components $u_h=z(h)^{-1}$. All these quasi-endomorphisms are defined over $N$. For $g\in H_\Sigma$ one has
\[
       g(u)_h=g\bigl(z(g^{-1}h)^{-1}\bigr)=z(h)^{-1}z(g).
\]
Clear a common denominator. The image is an elliptic subvariety, since the component indexed by $1\in H_\Sigma$ is a nonzero multiple of the identity map. Its conjugates have the same image, because precomposition by a quasi-isogeny does not change that image after clearing denominators. Galois descent for closed subvarieties gives an elliptic curve $E'\subset X$ over $K$, and the induced isogeny to $E'_N$ has cocycle $z$.

Its traces match at the completely split primes of $N/K$ outside finitely many exceptions. For $e=2$ they also vanish at inert primes of $M/K$, since the two lines are exchanged. Equation \eqref{almostsplit} proves the required agreement. Finally the proof of Proposition~\ref{p:exceptional} uses only the trace formula for the label, which we have established for these curves.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:iso}]
For a finite abelian group $B$ the order of $\Hom(B,\mu(F_E))$ is $|B/B^{w_E}|$ by the cyclic decomposition. It divides $|B|$ and its prime factors divide $w_E$. Since $|A_\Sigma|\le1/\delta$, formula \eqref{geomlabels} gives \eqref{isobound}.

For sharpness put $m=b_E(1/\delta)=2^i3^j$. Choose $i+j$ distinct rational primes greater than three, unramified in $M$. Adjoin to $M$ square roots of the first $i$ and cube roots of the remaining $j$ to obtain $N$. Each adjunction has its indicated degree by Eisenstein at a prime over the new rational prime, which is unramified in the previous fields by the polynomial discriminants. When $j>0$, $F_E=\Q(\sqrt{-3})$ and $M$ contains the cube roots of unity. Indeed the action on invariant differentials embeds $F_E$ equivariantly in $\overline K$, with image fixed by $\Gamma_M$. Hence $N/K$ is Galois and
\[
             \Gal(N/M)\simeq(\Z/2\Z)^i\times(\Z/3\Z)^j.
\]
When $e=2$, the nontrivial automorphism of $M/K$ extends to an involution fixing the chosen radicals, since the field they generate over $K$ has degree at most $m$ and its compositum with $M$ has degree $m$ over $M$. This involution acts by inversion on the displayed group. Thus all $m$ characters with values in $\mu(F_E)$ extend to cocycles as in the proof above. That construction applied to $N$ gives $m$ pairwise nonisogenous curves agreeing on the split primes of $N$ outside a finite set.

The latter primes have relative density $1/m$ in $P$. List them by increasing norm, breaking ties arbitrarily. Retain the $k$th prime if $\lfloor k m\delta\rfloor>\lfloor(k-1)m\delta\rfloor$. The retained fraction tends to $m\delta$, so the relative natural density is $\delta$. All $m$ curves still qualify, proving simultaneous sharpness.
\end{proof}

\subsection{Prescribed trivial central character}
\label{s:det}
Return to $\End_K(E)=\Z$. The same quotient also describes a restriction on the automorphic side. Write $\trset_0^{\,1}(E,\Sigma)$ for the candidates in Theorem~\ref{t:maximal} with trivial central character.

\begin{cor}\label{c:det}
Under the existence assumptions of Theorem~\ref{t:maximal} and $(\mathrm G^+)$, the labels of $\trset_0^{\,1}(E,\Sigma)$ are exactly $\widehat{B_\Sigma}$. Within this character group the labels arising from elliptic curves are precisely those of order dividing $w_E$.
\end{cor}
\begin{proof}
Trivial central character is equivalent to $\det R_\tau=\det V$ by the Frobenius determinant formula, Chebotarev and weak approximation. For $e=1$ the quotient of determinants is $\xi^2$. For $e=2$ it is $\xi\xi^c$ on $\Gamma_M$ and takes the value $\xi(c^2)$ on a lift of $c$, by the off-diagonal matrix of the induced action. This gives \eqref{anti}. Apply Theorem~\ref{t:isoexact}, identifying roots of unity via the chosen embedding.
\end{proof}

\begin{example}[Three distinct isogeny classes]\label{ex:three}
In Example~\ref{ex:s3} the splitting field attains the degree bound, so $A_\Sigma=A_3$. An element of order two acts by inversion and $w_E=6$. All three labels therefore come from elliptic curves. Explicitly, take
\[
           E_j:y^2=x^3+4^j,\qquad j=0,1,2.
\]
Writing $u=\sqrt[3]{2}$, the map $(x,y)\mapsto(u^{2j}x,2^jy)$ identifies $E_0$ with $E_j$ over $\Q(u)$. Thus all three point counts agree at good primes splitting completely in $\Q(u,\zeta_3)$. In fact they agree at $p\equiv2\bmod3$ as well, since cubing permutes the residue field. The combined test set has density $1/6+1/2=2/3$ and relative split density $1/3$. At $7$ the traces are $-4,5,-1$, respectively, proving that the three curves are pairwise nonisogenous over $\Q$. Thus they exhaust the possibilities even with density-zero exceptions.
\end{example}

\section{Level and unit refinements}\label{s:units}

We give two refinements of \eqref{level}. The first is local at finite places. The second uses rational classes arising from the centre and depends on the use of the diagonal scalar quotient in \eqref{space}.

\subsection{Oldvectors and Atkin--Lehner signs}
At a finite place suppress $v$ and let $\pi_v$ have trivial central character and conductor exponent $c$. For level exponent $m=c+n$ with $n\ge0$ put
\[
 w_m=\begin{pmatrix}0&1\\\varpi^m&0\end{pmatrix},\qquad
 a=\diag(\varpi^{-1},1).
\]
Then $w_m$ normalizes $K_0(m)$ and squares to a scalar. Denote by $\lambda_v$ the eigenvalue of $w_c$ on the new line. It equals the local root number $\epsilon(1/2,\pi_v)$ by \cite[Thm.~3.2.2]{Sc}, and equals $1$ for $c=0$.

\begin{prop}\label{p:sign}
If $u$ is a nonzero newvector, then $u_j=\pi_v(a^j)u$ for $0\le j\le n$ form a basis of $\pi_v^{K_0(m)}$. The involution sends $u_j$ to $\lambda_v u_{n-j}$. Thus prescribing $w_m$-sign $\eta$ replaces the factor $n+1$ in \eqref{level} for $U_0$ by
\begin{equation}\label{signlocal}
                    \frac{n+1+\eta\lambda_v\mathbf1_{2\mid n}}{2}.
\end{equation}
The replacements at distinct primes can be made simultaneously.
\end{prop}
\begin{proof}
Conjugating $K_0(m)$ by $a^{-j}$ on the left and $a^j$ on the right gives integral matrices with lower left entry divisible by $\varpi^{m-j}$. A linear dependence among the translates would make the span of all integral powers of $a$ on $u$ finite dimensional, by the resulting Laurent polynomial relation. A common open subgroup would then fix the span pointwise. Its conjugates by all powers of $a$ would do the same and would generate a subgroup containing both full unipotent root groups. Thus $\mathrm{SL}_2(K_v)$ would have nonzero invariants. Normality and irreducibility would force a representation through the determinant, contradicting genericity. The dimension is $n+1$ by \eqref{cass}.

The identity $w_m a^j=\varpi^{n-j}a^{n-j}w_c$ proves the reversal rule. Its trace is $\lambda_v$ for even $n$ and zero for odd $n$. Tensor products give the joint formula. On the rational space the matrices act by pullback and their central squares act trivially.
\end{proof}

\subsection{Rational exterior algebra of units}
Put $\Unit=\OK^\times\otimes_\Z\Q$ and $h=\dim\Unit=r+s-1$. Use the normalized archimedean absolute values, squared at complex places, and put $n_v=[K_v:\R]$. The logarithmic embedding identifies $\Unit_\R$ with the hyperplane of coordinate sum zero. Project onto this hyperplane along $(n_v)_v$. For $\lambda\in\Unit^\vee$ apply its real extension to the projection of
$\frac12(\log|\det g_v|_v)_{v\mid\infty}$.
The differential descends to the quotient. To compute its periods, note that a loop in a connected arithmetic component lifts with endpoints differing by an arithmetic element $\gamma$, and its period is $\frac12\lambda(\det\gamma)$ up to orientation. The determinant has unit finite components by compactness, so this period is rational. This argument can first be made at neat level and then descended. Write $L_\lambda$ for left cup product by the resulting rational class.

For $u\in\OK^\times$, choose $k>0$ even so that the finite scalar $u^k$ lies in $U$. At infinity the scalar path
\[
                  \bigl(|u|_v^{kt/n_v}\bigr)_{v\mid\infty},\qquad 0\le t\le1,
\]
induces a circle action on $Y_U$. At $t=1$ the rational scalar $u^k$, the finite level and the compact rotations identify the endpoint with the identity. Pull back along $S^1\times Y_U\to Y_U$, take the coefficient of the oriented generator of $H^1(S^1,\Q)$ in the first factor and divide by $k$. Denote this operation by $\iota_u$.

Passing to a multiple of $k$ multiplies the undivided coefficient by the covering degree. Taking a common $k$ and the diagonal circle gives additivity in $u$, hence a linear operation in $\Unit$. These constructions respect level changes, translations and reflections. For translations use a common $k$ at the levels involved and centrality of the path. In particular the operations commute with the finite Hecke correspondences.

The circle pullback is multiplicative, making $\iota_u$ a graded derivation. Interchanging two circle factors reverses their top class, and integration of the log determinant along one loop gives $\lambda(u)$ after division by $k$. Consequently
\begin{equation}\label{relations}
 \iota_u\iota_w+\iota_w\iota_u=0,\qquad
 \iota_uL_\lambda+L_\lambda\iota_u=\lambda(u)\,\mathrm{id}.
\end{equation}

\begin{prop}\label{p:units}
Let $B^\bullet$ be any graded subspace of $H^\bullet(Y_U,\Q)$ stable under these operations. Put $B^\bullet_0=\bigcap_{u\in\Unit}\ker(\iota_u|_{B^\bullet})$. Cup product induces a natural isomorphism
\[
         \bigwedge\nolimits^\bullet\Unit^\vee\otimes B^\bullet_0
                      \ \xrightarrow{\ \sim\ }\ B^\bullet .
\]
In particular for $B^\bullet=\HH^\bullet_U(E)^\eps$ under \Mhyp\ one has
\[
               \sum_q\dim_\Q B^q_0\,t^q=t^b(1+t)^s\dim_\C \pi(E)^U .
\]
For the spaces in \eqref{sumU} the same formula holds with the sum of the finite dimensions.
\end{prop}
\begin{proof}
For a dual basis pair write $D_i=\iota_{u_i}$ and $L_i=L_{\lambda_i}$. By \eqref{relations},
$x=(x-L_iD_ix)+L_iD_ix$ gives $B=\ker D_i\oplus L_i\ker D_i$. The other pairs preserve $\ker D_i$. Induction proves the asserted isomorphism and identifies the projector onto $B_0$ as $\prod_i(1-L_iD_i)$. Its kernel is the positive exterior-degree summand, so the projection is independent of bases. Divide \eqref{grade} by $(1+t)^h$.
\end{proof}

\begin{cor}
For a finite family $\mathcal E$ of pairwise nonisogenous curves over $K$ satisfying Theorem~\ref{t:coho}, all of conductor dividing $\mm$, let $B^\bullet=H^\bullet(Y_{U_i(\mm)},\Q)^\eps$. With $\tau_K$ the ideal divisor function,
\[
         \binom{s}{j}\sum_{E\in\mathcal E}\tau_K(\mm/\N_E)
                     \ \le\ \dim_\Q B^{b+j}_0 .
\]
\end{cor}
\begin{proof}
Agreement of almost all traces would give isomorphic rational Tate modules by Chebotarev and semisimplicity, hence a $K$-isogeny by Faltings. The distinct systems have direct sum. Apply Proposition~\ref{p:units} and \eqref{level}.
\end{proof}

\begin{example}[Mixed signature]
Base change the curve of \Sref{s:275} to $K=\Q(\sqrt[3]{2})$. The polynomial $X^3-2$ has discriminant $-108$ and factors modulo $11$ as one linear and one irreducible quadratic factor. The two primes remain split multiplicative, so $\N_E=11\OK$. The same residue degrees occur above $5$. Counting gives $\#E(\F_5)=5$, hence traces $1$ and $1^2-2\cdot5=-9$ at the two primes. Let $\pp$ be the degree-one prime above $5$.

Under \Mhyp, at $U_0(\N_E\pp^m)$ the polynomial per real sign is $(m+1)t^2(1+t)^2$, and after the common kernel of the unit contractions is taken it is $(m+1)t^2(1+t)$. At $m=2$ the dimensions in degree three split as $4$ and $2$ under the two Atkin--Lehner signs at $\pp$, since $\lambda_\pp=1$. These are deductions from the formulas, without a numerical computation of the cohomology.
\end{example}

\subsection{Quadratic twists and extensions of the base field}

Write $\pi_K(E)$ for the unitary representation of \Sref{s:ell}, including its infinite components. The following compatibility is on the level of parameters and representations.

\begin{prop}\label{p:change}
Assume \Mhyp\ for $E/K$ as in Theorem~\ref{t:coho}.
\begin{enumerate}
\item For a quadratic character $\chi$ of $\Gamma$, the conclusions for all good primes in Theorem~\ref{t:coho} hold for $E^\chi$ with $\pi_K(E)\otimes\chi$. At good reduction for $E$ the conductor exponent of $E^\chi$ is twice the conductor exponent of $\chi_v$. At every place unramified for $\chi$ the original exponent is unchanged.
\item Let $L/K$ be a finite extension such that $\End_L(E)=\Z$. Assume \Mhyp\ also for $E_L/L$. For each finite $w\mid v$ one has
\[
       \rec_w(\pi_L(E_L)_w)\simeq
       \rec_v(\pi_K(E)_v)|_{W_{L_w}},
\]
where restriction includes the induced monodromy operator.
\end{enumerate}
\end{prop}
\begin{proof}
The twisting cocycle is central, so the action on geometric endomorphisms is unchanged. The Tate module and the corresponding local parameters are tensored with $\chi$, which equals its own inverse. The automorphic twist is still cuspidal of weight two and has trivial central character. Thus the proof of Theorem~\ref{t:coho} for all good primes applies directly. At good reduction the twisted inertia representation is two copies of the character, giving the asserted conductor even in residue characteristic two. Unramified twists preserve \eqref{cond}. On automorphic functions multiplication by $\chi(\det g)$ changes the real sign $\eps$ by the restriction of $\chi_\infty\circ\det$ to $\Delta$. The finite level can change.

For the second assertion use the same auxiliary prime away from $v$. The Tate module over $L$ is the restriction of that over $K$. In the inertia exponential formula the tame character restricts to a nonzero multiple of the local tame character. With nonzero monodromy the two-dimensional special parameter has two distinct Weil characters and a diagonal change of basis absorbs the multiple. Frobenius semisimplification commutes with restriction, since the commuting unipotent part of Frobenius restricts by the residue degree. Finally $|\cdot|_v$ restricts to $|\cdot|_w$, so the half-norm twist is compatible.
\end{proof}

\section{Hecke fields and the elliptic or quaternionic alternative}\label{s:converse}

We prove Theorem~\ref{t:inverse}. Throughout this section $\pi$ has weight two and trivial central character, and $(A,\varphi)$ is supplied by \Whyp. We write $F=\varphi(F_0)$ and identify $F_0$ with $F$ through the marking.

\subsection{The conjugate systems}
By the trace-field clause of \Whyp, almost all traces belong to $F$. Remove an exceptional set and take the subfield generated by the remaining traces after any further finite deletion. The same clause forces that subfield to contain $F$, proving stabilization. At a spherical place unitarity and trivial central character give $\{\bar\alpha_v,\bar\beta_v\}=\{\alpha_v^{-1},\beta_v^{-1}\}=\{\alpha_v,\beta_v\}$. Thus $F\subset\R$. Since $F$ is either totally real or CM by \Whyp, it is totally real.

For $\sigma:F\hookrightarrow\C$ extend $\sigma$ to an automorphism of $\C$. By Clozel's conjugation theorem in the split case \cite[Thm.~7.17 and Rem.~7.18]{GR}, the conjugate finite representation belongs to a weight-two cuspidal $\pi^\sigma$. Indeed the coefficient system is trivial and the archimedean cohomological type in even rank is uniquely determined. The unnormalized double coset is rational, so its eigenvalue is $\sigma(a_v(\pi))$ almost everywhere. This uses no choice of a conjugate square root of $q_v$. The central character is still trivial. Strong multiplicity one gives independence of the extension of $\sigma$, and the trace-field property distinguishes different embeddings.

It follows also that $a_v(\pi)\in F$ at \emph{every} spherical place, by invariance under $\Aut(\C/F)$. The dimensions of all spaces of compact invariants at finite places are preserved by conjugation, and \eqref{cass} gives $\N_{\pi^\sigma}=\N_\pi$.

\subsection{From good polynomials to all local parameters}
For each $\ell$, decomposing by the embeddings $\lambda:F\hookrightarrow\lbar$ gives, by \Whyp,
\begin{equation}\label{Tdecomp}
       V_\ell(A)\simeq\bigoplus_{\lambda}W_\lambda^{\oplus d},
       \qquad
       \det(X-W_\lambda(F_v))=
           X^2-\lambda(a_v(\pi))X+q_v
\end{equation}
for almost all $v$. For a fixed $\ell$ there are only finitely many embeddings. Under $\iota_\ell$ they run over all $\sigma$ in the preceding subsection. The characteristic polynomials on $V_\ell(A)^\vee$ at geometric Frobenius are the same as those on $V_\ell(A)$ at arithmetic Frobenius. Consequently the unitary sum $\Pi_A|\det|^{1/2}$ from \Mhyp\ and the isobaric sum on the right below have identical Satake multisets almost everywhere. This gives
\begin{equation}\label{alliso}
       \Pi_A|\det|^{1/2}\simeq
       \mathop{\boxplus}_{\sigma:F\hookrightarrow\C}
                  (\pi^\sigma)^{\boxplus d}.
\end{equation}
Here the equality as isobaric data follows from generalized strong multiplicity one \cite[\S4.3]{Cg}. Equivalently, pairing against each $\widetilde{\pi^\sigma}$ gives a pole of order $d$ at one. Each summand contributes at most one pole, and only a copy of $\pi^\sigma$ can contribute one. The forced ranks already total $2df$.

Apply the all-place clause of \Mhyp\ to \eqref{alliso} and untwist. This proves \eqref{wd-converse}, including the nilpotent operators. It is essential here that the degree-one representation of the \emph{whole} variety was used in \eqref{Tdecomp}. Additivity of conductors and the equality of the conjugate levels prove the conductor formula. More precisely,
\begin{align}
 L_f(A,z)&=\prod_{\sigma:F\hookrightarrow\C}L_f(\pi^\sigma,z-\tfrac12)^d,\label{prodL}\\
 \#\widetilde A(k_v)&=
       N_{F/\Q}(1+q_v-a_v(\pi))^d\qquad(v\nmid\N_\pi).\label{prodP}
\end{align}
Indeed $A$ has good reduction there by N\'eron--Ogg--Shafarevich \cite[Thm.~1]{ST}. The unramified quadratic polynomials in \eqref{wd-converse} have roots among the Frobenius roots of $A$, so their traces are integral. Evaluating the full characteristic polynomial at one proves \eqref{prodP}. In particular the rational-trace case does not require an extra integrality hypothesis.

If two simple varieties give the same data, the power of each by the dimension of the other has the same good Frobenius polynomials as the opposite power. Chebotarev, semisimplicity and Faltings give an isogeny between the powers. A nonzero map between the two simple factors is then an isogeny.

\subsection{The division index and the real type}
When $d=1$, $D=F$ and $\dim A=f$. Suppose $d=2$. Then $D$ is a quaternion division algebra over $F$, and the real-place clause in \Whyp\ excludes a real place of $K$. We prove total indefiniteness, i.e. splitting of $D$ at every real embedding of its centre.

Choose a polarization over $K$ and write $\dagger$ for the resulting Rosati involution. Its restriction to $F$ is the identity. In fact, on $F\otimes_\Q\R=\prod_\sigma\R$ it permutes the primitive idempotents. A moved idempotent $p$ would satisfy $pp^\dagger=0$, contrary to positivity. For this positivity, embed $K$ in $\C$ and use the positive metric obtained from the Riemann form and the complex structure on real homology. Endomorphisms commute with the complex structure, so their Rosati adjoints are adjoints for this metric.

In particular the different $\lambda$-summands in \eqref{Tdecomp} are mutually orthogonal for the Weil pairing. On one summand write $W_\lambda\otimes M_\lambda$ with $M_\lambda$ the two-dimensional multiplicity space. By \eqref{Tdecomp} and Chebotarev, $\det W_\lambda$ is cyclotomic. Schur's lemma shows that the determinant pairing spans the equivariant pairings of $W_\lambda$ into $\lbar(1)$. The polarization, being alternating and nondegenerate, is therefore the product of that alternating pairing and a nondegenerate symmetric form on $M_\lambda$.

By Faltings, $D\otimes_{F,\lambda}\lbar$ acts as $\End(M_\lambda)$. Its involution is adjoint to the symmetric form and has fixed-space dimension three. The dimension descends to $F$ and remains three at each real place, being the nullity of the $F$-linear map $\dagger-1$. A Hamilton component would then contain a nonzero fixed element of reduced trace zero. Its square would be a negative scalar on that component, impossible for a self-adjoint operator on the corresponding nonzero real homology summand. This proves total indefiniteness.

\subsection{Potential reduction}
Over a finite extension giving semistable reduction at a fixed place, let $T$ be the torus of the connected special fibre. Endomorphisms extend by the N\'eron mapping property and preserve the maximal torus. If $\dim T>0$, this yields a unital $D$-module $X_*(T_{\overline k})\otimes_\Z\Q$. Its dimension is at least $[D:\Q]=d^2 f$ since $D$ is division. But $\dim T\le df$. Thus $d=2$ forces good reduction after the extension. For $d=1$ a positive toric rank must equal $f$.

In the case $d=2$, the inertia logarithm is zero everywhere and hence so is every monodromy operator in \eqref{wd-converse}. By \eqref{cond} no prime has conductor exponent one for $\pi$. This proves Theorem~\ref{t:inverse}. For $F=\Q$, the order in $\Q$ in the elliptic case is $\Z$, and the other case gives an abelian surface with indefinite quaternion division endomorphisms over $K$. Equations \eqref{prodL} and \eqref{prodP} give Corollary~\ref{th:gms}. See also \cite[Thm.~4.2]{SS} for potential good reduction of fake elliptic curves.

\begin{cor}[Quaternionic formulation]\label{c:qm}
There is a variety $A'$ of dimension $2f$ with multiplication over $K$ by a quaternion algebra over $F$ and with finite $L$-function $\prod_\sigma L_f(\pi^\sigma,z-\tfrac12)^2$.
\end{cor}
\begin{proof}
Take $A'=A^{2/d}$. The endomorphism algebra is $M_2(F)$ when $d=1$ and $D$ otherwise. Apply \eqref{prodL}. This recovers the formulation in \cite[\S1, (1.1)]{Bi}.
\end{proof}

\subsection{A trace criterion at each coefficient prime}
For a finite prime $\mathfrak l$ of $F$ above $\ell$ let $F_{\mathfrak l}$ denote its completion and $D_{\mathfrak l}=D\otimes_F F_{\mathfrak l}$. Use the natural map $F\to F_{\mathfrak l}$ when reading Hecke traces.

\begin{prop}\label{p:brauer}
There is a unique continuous class function $t_{\mathfrak l}:\Gamma\to F_{\mathfrak l}$ with $t_{\mathfrak l}(F_v)=a_v(\pi)$ at almost all places. Extend it linearly to $R=F_{\mathfrak l}[\Gamma]$. Then
\[
 \frac{R}{\{x:t_{\mathfrak l}(xy)=0\ \text{for every }y\in R\}}
 \ \simeq\
 \begin{cases}
 M_2(F_{\mathfrak l})&d=1,\\
 D_{\mathfrak l}^{\mathrm{op}}&d=2 .
 \end{cases}
\]
In particular $d=1$ exactly when all these algebras split. For $v\nmid\ell\N_\pi$, either of the following tests implies splitting at $\mathfrak l$.
\begin{enumerate}
\item $t_{\mathfrak l}(F_v)^2-4q_v$ is a nonzero square in $F_{\mathfrak l}$.
\item For every embedding $\lambda:F\hookrightarrow\lbar$ the element $\lambda(a_v(\pi))^2-4q_v$ is a nonzero square in the chosen copy of $F_{\mathfrak l}$ in $\lbar$.
\end{enumerate}
In the rational case a single test of $a_v(\pi)^2-4q_v$ in $\Q_\ell$ therefore suffices at any such $v$.
\end{prop}
\begin{proof}
On the $\mathfrak l$-component of the rational Tate module take the $F_{\mathfrak l}$-trace divided by $d$. Existence and uniqueness follow from \eqref{Tdecomp} and Chebotarev. By Faltings and double centralizers, the image of $R$ is the centralizer of $D_{\mathfrak l}$ on this $2d$-dimensional space. When $d=2$ the space is the regular left $D_{\mathfrak l}$-module, for both the split and division possibilities. After scalar extension the normalized trace on the image is the ordinary two-by-two trace. Its trace pairing is nondegenerate, which identifies the indicated ideal with the kernel of the action. A totally indefinite division quaternion algebra must ramify at some finite place by the local-global classification \cite[Main Thm.~14.6.1]{Vo}.

At a prime in the statement, the reduced characteristic polynomial is $X^2-t_{\mathfrak l}(F_v)X+q_v$ by the cyclotomic determinant. An element of a division algebra annihilated by a product of distinct linear factors must be scalar and would have repeated reduced roots. This proves the first test. To see that the second implies the first, take a root $z$ of the reduced polynomial in $\lbar$. By \eqref{wd-converse} it is a root of $X^2-\lambda(a_v(\pi))X+q_v$ for some $\lambda$. Both polynomials have other root $q_v/z$ and hence the same trace.
\end{proof}

\begin{remark}
On the cofinite set of \eqref{Tdecomp} the first test uses the prescribed embedding of $a_v(\pi)$. The unmarked direct sum in \eqref{wd-converse} alone need not label individual factors by embeddings at excluded primes. The second test avoids making such an identification.
\end{remark}

\subsection{Optional marked local compatibility}\label{s:mark}

One can replace the second test by a test at a single specified embedding using a further, marked part of the source. We state it separately since Theorems~\ref{t:coho}--\ref{t:count} do not require it.

\medskip
\noindent\textbf{$(\mathrm W_{\mathrm{loc}})$.}
For the pair $(A,\varphi)$ of \Whyp\ there is an arithmetic cuspidal parameter family $\psi$ of rank two with unitarization $\Pi^u$, having Frobenius eigenvalues $\sqrt{q_v}\alpha_v,\sqrt{q_v}\beta_v$ almost everywhere before unitarization. For every identification $\iota:\lbar\simeq\C$ the dual of the constituent marked by $\iota^{-1}\circ\varphi$ has finite Weil--Deligne parameters $\psi_v$ after transport by $\iota$ and Frobenius semisimplification, at $v\nmid\ell$.
\smallskip

\begin{cor}\label{c:marked}
With $(\mathrm W_{\mathrm{loc}})$ in addition, one has
\[
 \iota_\ell\WD_v(W_\lambda^\vee)^{\Fss}
   \simeq \rec_v(\pi^{\iota_\ell\lambda}_v)\otimes|\cdot|_v^{-1/2}
\]
if the marked input is taken for each conjugately marked pair. For the original marking alone, $t_{\mathfrak l}(F_v)=a_v(\pi)$ in $F_{\mathfrak l}$ for every $v\nmid\ell\N_\pi$.
\end{cor}
\begin{proof}
For the original marking, $\Pi^u\simeq\pi$ by the almost-everywhere traces and Theorem~\ref{t:abel}. Fix a realization of $\mathfrak l$ by an embedding $\lambda:F\hookrightarrow\lbar$ and choose $\iota$ with $\iota\lambda$ the given inclusion $F\subset\C$. Such a choice is obtained by composing $\iota_\ell$ with an automorphism of $\C$ extending the required embedding of the number field. The marked compatibility identifies the dual parameter at each indicated prime. In particular its geometric trace is $a_v(\pi)$ after transport, which is the assertion on arithmetic traces. Applying the argument with marking $\iota_\ell\lambda$ and identification $\iota_\ell$ proves the displayed formula. The conjugate marking gives the conjugate traces by the polynomial clause in \Whyp\ and the rank and correspondence clauses of Appendix~\ref{app:gln}.
\end{proof}

\appendix
\section{Arithmetic source declarations}\label{app:gln}

We give the dependencies for \Mhyp\ and \Whyp\ in the anonymous development \cite{gln}. The two entry points in \texttt{Results/Main.lean} are
\begin{center}\small
\res{111-L120}{\texttt{Results.words}}\quad and\quad
\res{211-L221}{\texttt{Results.weights\_zero\_one\_iff\_abelian\_varieties}}.
\end{center}
The following references are to \texttt{Challenge.lean}, which specifies the targets. The proofs are supplied separately. We use the classical interpretations stated in \Sref{s:inputs}. Verification of the formal terms against the specified targets and validation of those interpretations are distinct tasks. See the account \cite[\S\S16, 22]{Guide} and the verification records \cite{MIT}.

\subsection{Degree-one modularity}
Take the local data from \code{37621-L37625}{the first declaration} and \code{8289-L8292}{\texttt{LLC}}, and use the same data in \code{37686-L37690}{the second declaration}. In the conjunct quantified over number fields use \code{33885}{\texttt{AbelGeometry.Clauses}}.
\begin{center}\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}@{\hspace{.022\linewidth}}p{.73\linewidth}@{}}
\toprule
Specification lines & Mathematical content used for \Mhyp\\
\midrule
\code{33866}{33866}, \code{33842-L33851}{33842--51} &
One triple of dimension, family and factor data is chosen before varying $\ell$. Degree-one cohomology uses the dual Tate representation.\\
\code{24540-L24548}{24540--48}, \code{9635-L9638}{9635--38} &
Rank $2g$, Hodge multiplicities and the Galois predicate on the semisimplification. The degree-one comparison permits the dual itself.\\
\code{24532-L24534}{24532--34}, \code{24241-L24245}{24241--45}, \code{23577}{23577}, \code{8817-L8834}{8817--34} &
The weight-one factor clause has isobaric exponent $-1/2$. The family is a direct sum at all places. The unitary twist is by $+1/2$.\\
\code{24258-L24264}{24258--64}, \code{24303-L24304}{24303--04}, \code{24096-L24097}{24096--97} &
Irreducibility gives cuspidality for this family. Compare the model field using an identification of algebraic closures.\\
\code{24249-L24255}{24249--55}, \code{19504-L19512}{19504--12}, \code{19564-L19573}{19564--73} &
Compatibility of the transported representation, the local Weil--Deligne assertion and the weight formula for the isobaric sum.\\
\code{23571-L23597}{23571--97}, \code{23653-L23654}{23653--54}, \code{9098-L9102}{9098--9102} &
The model dictionary compares places, cusp modules and parameter families. Its uniqueness clause makes the cuspidal family a singleton.\\
\bottomrule
\end{tabular}
\end{center}

At $\ell\nmid q_v$ the relevant branch of \code{9545-L9547}{\texttt{IsWeilDeligne}} is the \code{1254-L1259}{inertia exponential identity}. The definition of \code{1210-L1212}{Frobenius semisimplification} retains $N$. The clause \code{24253-L24254}{\texttt{IsCompatible.weilDeligne}} identifies the transported member, and \code{8810-L8813}{\texttt{Rep.Rec}} supplies its local representation. The same intertwiner compares the twisted monodromy operators in \code{8244-L8252}{the local correspondence}. At infinity the \code{19510-L19512}{weight formula} applied to \code{24543}{the two Hodge indices} gives $(1-2a,-1/2)$ for $a=0,1$. In the \code{8734}{character convention} $(l,u)$ means $(z/|z|)^l |z|^{2u}$. Twisting gives exponents $1/2-a$ and $a-1/2$, as required in \Mhyp.

\begin{samepage}
\subsection{Marked varieties and trace fields}
Use the first conjunct of \code{37686-L37690}{the weight-zero-one theorem}, then the correspondence of \code{19339-L19341}{19339--41}. The rank-two assertion is read with the unitary normalization of the Satake multiset.
\begin{center}\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}@{\hspace{.022\linewidth}}p{.73\linewidth}@{}}
\toprule
Specification lines & Mathematical content used for \Whyp\\
\midrule
\code{3947-L3955}{3947--55}, \code{4038-L4042}{4038--42}, \code{19306-L19313}{19306--13} &
A weight form has a bounded nonzero cusp function, a cofinite Satake system and specified infinitesimal characters. Boundedness for the compact-finite cusp vector follows from rapid decay \cite[Thm.~A]{MS}.\\
\code{3975-L3979}{3975--79}, \code{4013-L4021}{4013--21} &
The first Hecke eigenvalue in rank two uses $\sqrt{q_v}$ times the first elementary symmetric function.\\
\code{19110-L19133}{19110--33}, \code{19316-L19320}{19316--20} &
Marked simple varieties up to marked isogeny correspond to forms up to agreement almost everywhere. The endomorphism rank is $d^2[F:\Q]$.\\
\code{19170-L19188}{19170--88}, \code{19072-L19078}{19072--78} &
The constituent fills its central eigenspace with multiplicity $d$. The polynomial uses arithmetic Frobenius on the covariant module.\\
\code{19321-L19328}{19321--28}, \code{19332-L19337}{19332--37} &
Compatibility over embeddings, rank and multiplicity, trace-field test, dimension, type of centre and real-place divisibility.\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}

The cofinite polynomial clause suffices for \eqref{Tdecomp}. Formula \eqref{wd-converse} uses the separate application of \Mhyp\ to $A$, together with isobaric uniqueness. No inverse matching between independently constructed markings is needed.

For the optional statement in \Sref{s:mark}, the additional source clauses are \code{33877-L33885}{\texttt{Forms.family} and \texttt{Forms.pairs}}. The former supplies a family satisfying \code{33853-L33855}{\texttt{Same}}, whose \code{9400-L9401}{Frobenius assertion} is cofinite. The latter takes a matching pair to \code{24550-L24553}{\texttt{Belongs}} for this family. The quantifier over identifications in that predicate marks the constituent before applying \code{24258-L24264}{\texttt{IsGaloisSide}} and the local comparison above. This is the extra information used to label the individual local factors.

\section*{Attribution and preparation}
The original \href{https://hexagonmath.org/2612.11276v1}{note of 29 December 2026} gave the conditional cohomological deduction. The \href{https://hexagonmath.org/2612.11276v2}{preceding public revision} included the single-competitor density thresholds and the rational-trace alternative. The present work treats simultaneous agreement, finite Frobenius conditions, sharp isogeny-class counts and arbitrary trace fields in the trivial-character case. A related analytic continuation claim is recorded in \cite{Ra}.

The anonymous authors of \gln\ supply the arithmetic inputs. At the contributor's direction, OpenAI Codex inspected the formal statements, compared the literature, developed and reviewed the deductions, checked examples and prepared the manuscript. The text is primarily AI-generated. No independent Lean formalization or priority claim is made.


\begin{thebibliography}{99}
\bibitem{gln}Anonymous, \href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\gln}, Lean source, 29 December 2026. Commit \texttt{9924a353b78b}.

\bibitem{BB}V. Blomer and F. Brumley, \href{https://doi.org/10.4007/annals.2011.174.1.18}{On the Ramanujan conjecture over number fields}, \emph{Ann. of Math.} \textbf{174} (2011), 581--605.

\bibitem{BS}A. Borel and J.-P. Serre, \href{https://doi.org/10.1007/BF02566134}{Corners and arithmetic groups}, \emph{Comment. Math. Helv.} \textbf{48} (1973), 436--491.

\bibitem{BCDT}C. Breuil, B. Conrad, F. Diamond and R. Taylor, \href{https://doi.org/10.1090/S0894-0347-01-00370-8}{On the modularity of elliptic curves over $\Q$: wild 3-adic exercises}, \emph{J. Amer. Math. Soc.} \textbf{14} (2001), 843--939. \href{https://math.stanford.edu/~conrad/papers/tswfinal.pdf}{Author version}.

\bibitem{BH}C.~J. Bushnell and G. Henniart, \href{https://doi.org/10.1007/3-540-31511-X}{The Local Langlands Conjecture for $\GL(2)$}, Grundlehren der mathematischen Wissenschaften \textbf{335}, Springer, 2006.

\bibitem{Cg}J.~W. Cogdell, \href{https://people.math.osu.edu/cogdell.1/ictp-www.pdf}{Notes on $L$-functions for $\GL_n$}, ICTP, Trieste, 2000, \S\S4.2--4.4.

\bibitem{Bi}J. Cremona, L. Demb\'el\'e, A. Pacetti, C. Schembri and J. Voight, \href{https://arxiv.org/abs/1907.12103v2}{On rational Bianchi newforms and abelian surfaces with quaternionic multiplication}, arXiv:1907.12103v2.

\bibitem{DR}N. Darshan and A. Raghuram, \href{https://arxiv.org/abs/2407.10859v3}{Cuspidal cohomology of $\GL(n)$ over a number field}, arXiv:2407.10859v3.

\bibitem{Del}P. Deligne, \href{https://publications.ias.edu/book/export/html/365}{Les constantes des \'equations fonctionnelles des fonctions $L$}, \emph{Modular Functions of One Variable II}, Lecture Notes in Mathematics \textbf{349}, Springer, 1973, 501--597, \S8.

\bibitem{DNS}M. Derickx, F. Najman and S. Siksek, \href{https://arxiv.org/abs/1901.03436}{Elliptic curves over totally real cubic fields are modular}, arXiv:1901.03436.

\bibitem{Fa}G. Faltings, \href{https://doi.org/10.1007/BF01388432}{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, \emph{Invent. Math.} \textbf{73} (1983), 349--366, and \href{https://doi.org/10.1007/BF01388572}{erratum}, \textbf{75} (1984), 381.

\bibitem{Fit}F. Fit\'e, \href{https://arxiv.org/abs/2108.11555v2}{On a local-global principle for quadratic twists of abelian varieties}, arXiv:2108.11555v2.

\bibitem{Fr}J. Franke, \href{https://doi.org/10.1016/S0012-9593(98)80015-3}{Harmonic analysis in weighted $L_2$-spaces}, \emph{Ann. Sci. \'Ecole Norm. Sup.} \textbf{31} (1998), 181--279, Theorem~18.

\bibitem{FS}J. Franke and J. Schwermer, A decomposition of spaces of automorphic forms, and the Eisenstein cohomology of arithmetic groups, \emph{Math. Ann.} \textbf{311} (1998), 765--790, \S\S1.2--1.4.

\bibitem{FLHS}N. Freitas, B.~V. Le Hung and S. Siksek, \href{https://arxiv.org/abs/1310.7088}{Elliptic curves over real quadratic fields are modular}, \emph{Invent. Math.} \textbf{201} (2015), 159--206.

\bibitem{GR}H. Grobner and A. Raghuram, \href{https://arxiv.org/abs/1102.1872v5}{On some arithmetic properties of automorphic forms of $\GL_m$ over a division algebra}, arXiv:1102.1872v5.

\bibitem{GMS}X. Guitart, M. Masdeu and M.~H. \c{S}eng\"un, \href{https://arxiv.org/abs/1501.02936v2}{Uniformization of modular elliptic curves via $p$-adic periods}, arXiv:1501.02936v2, \href{https://arxiv.org/pdf/1501.02936v2\#page=1}{Conjecture 1.1}.

\bibitem{Har}M. Harris, \href{https://webusers.imj-prg.fr/~michael.harris/SatoTate/notes/Monomialreps.pdf}{Monomial representations}, Eilenberg lecture 3, theorem on pp.~1--2.

\bibitem{KPR}M. Kulkarni, V.~M. Patankar and C.~S. Rajan, \href{https://arxiv.org/abs/1403.5635v3}{Locally potentially equivalent two dimensional Galois representations and Frobenius fields of elliptic curves}, arXiv:1403.5635v3.

\bibitem{MRS}B. Mazur, K. Rubin and A. Silverberg, \href{https://arxiv.org/abs/math/0609066v2}{Twisting commutative algebraic groups}, arXiv:math/0609066v2, \S4.

\bibitem{MS}S.~D. Miller and W. Schmid, \href{https://arxiv.org/abs/1106.2149}{On the rapid decay of cuspidal automorphic forms}, arXiv:1106.2149, Theorem~A.

\bibitem{Raj}C.~S. Rajan, \href{https://doi.org/10.1155/S1073792898000142}{On strong multiplicity one for $\ell$-adic representations}, \emph{Int. Math. Res. Not.} (1998), no.~3, 161--172, Theorem~3.

\bibitem{Ram}D. Ramakrishnan, \href{https://arxiv.org/abs/1806.08429}{A theorem on $\GL(n)$ \`a la Tchebotarev}, arXiv:1806.08429 (2018).

\bibitem{Ra}S.~S. Rangineeni, \href{https://doi.org/10.5281/zenodo.25755216}{The Hasse--Weil Analytic Continuation Conjecture for Elliptic Curves over Arbitrary Number Fields. A Lean 4 Modularity Bridge}, Zenodo 25755216, 29 December 2026. Public abstract.

\bibitem{Guide}M.~O. Rubinstein (contributor), \href{https://hexagonmath.org/2701.00220v1}{The proofs in \texttt{constantterm/gln}}, Hexagon 2701.00220v1, \S\S16 and 22.

\bibitem{Sc}R. Schmidt, \href{https://math.unt.edu/~schmidt/papers/gl2.pdf}{Some remarks on local newforms for $\GL(2)$}, \S\S1.2, 3.1--3.2.

\bibitem{Sch}P. Scholze, \href{https://doi.org/10.4007/annals.2015.182.3.3}{On torsion in the cohomology of locally symmetric varieties}, \emph{Ann. of Math.} \textbf{182} (2015), 945--1066. \href{https://arxiv.org/pdf/1306.2070v2\#page=102}{Corollary V.4.2}.

\bibitem{SS}M.~H. \c{S}eng\"un and S. Siksek, \href{https://doi.org/10.4171/CMH/437}{On the asymptotic Fermat's last theorem over number fields}, \emph{Comment. Math. Helv.} \textbf{93} (2018), 359--375. \href{https://ems.press/content/serial-article-files/43465\#page=7}{Conjecture 4.1 and Theorem 4.2}.

\bibitem{ST}J.-P. Serre and J. Tate, \href{https://doi.org/10.2307/1970722}{Good reduction of abelian varieties}, \emph{Ann. of Math.} \textbf{88} (1968), 492--517, Theorem~1.

\bibitem{Si}J.~H. Silverman, \href{https://doi.org/10.1007/978-1-4612-0851-8}{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics \textbf{151}, Springer, 1994, Ch.~V, the Tate curve.

\bibitem{Avatar}\href{https://math.stanford.edu/~conrad/DarmonCM/2011Notes/algebraicHeckecharacters.pdf\#page=8}{Algebraic Hecke Characters}, \href{https://math.stanford.edu/~conrad/DarmonCM/}{Stanford seminar on complex multiplication}, lecture 4, pp.~1 and 8.

\bibitem{MIT}A.~V. Sutherland, \href{https://math.mit.edu/~drew/gln/}{Verification files for Lean proofs of Langlands reciprocity for $\GL_n$ and related results}, MIT, accessed 3 January 2027. The checked commit and the pinned source differ only in the \href{https://github.com/constantterm/gln/compare/2e2c0bfdd88e...9924a353b78b2920c20fdf585ae0e302d6206451}{README}.

\bibitem{Th}J.~A. Thorne, \href{https://doi.org/10.4171/8ECM/12}{Elliptic curves and modularity}, \emph{8th European Congress of Mathematics}, EMS Press (2023), 643--662.

\bibitem{Vo}J. Voight, \href{https://jvoight.github.io/quat-book.pdf}{Quaternion Algebras}, Graduate Texts in Mathematics \textbf{288}, Springer, 2021.

\bibitem{Wal}N. Walji, \href{https://arxiv.org/abs/1308.1469}{Further refinement of strong multiplicity one for $\GL(2)$}, arXiv:1308.1469.

\bibitem{Wong}P.-J. Wong, \href{https://arxiv.org/abs/2203.10436}{Refinements of strong multiplicity one for $\GL(2)$}, \emph{Math. Res. Lett.} \textbf{29} (2022), 559--598.
\end{thebibliography}
\end{document}